\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{enumitem,xcolor,tikz}
\definecolor{ink}{HTML}{163654}
\definecolor{teal}{HTML}{006C69}
\definecolor{amber}{HTML}{A64312}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  pdftitle={Corner Laws and Row Fluctuations in Random Contingency Tables with Exceptional Margins},
  pdfauthor={Da Wu},pdfsubject={Phase transitions and central limit theorems for random integer matrices},
  pdfkeywords={Contingency tables, phase transitions, central limit theorem, geometric approximation, integer matrices}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\Law}{\mathcal L}
\newcommand{\Geom}{\operatorname{Geom}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Birk}{\mathcal B}
\newcommand{\Gm}{\Gamma_n}
\newcommand{\arx}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:\,#1}}
\definecolor{steel}{HTML}{52687F}
\definecolor{guide}{HTML}{CED7DE}
\newenvironment{illustration}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}\centering
  \refstepcounter{figure}\label{#1}}{\end{minipage}\par\medskip}
\newcommand{\figtext}[1]{\par\smallskip\parbox{.97\linewidth}{\small\textbf{Figure~\thefigure.} #1}}
\tikzset{axis/.style={draw=steel,line width=.5pt},
  level/.style={draw=guide,line width=.35pt}, trace/.style={ink,line width=1.15pt},
  second/.style={teal,line width=1.15pt,dashed},
  third/.style={amber,line width=1.3pt,dash pattern=on 1.4pt off 1.6pt},
  head/.style={font=\small\bfseries,text=ink}}
\def\densBelow{%
  (0,1.5251353) (0.0625,1.4299364) (0.125,1.3354531) (0.1875,1.2423503) (0.25,1.1512325)
  (0.3125,1.0626385) (0.375,0.9770383) (0.4375,0.8948314) (0.5,0.8163461) (0.5625,0.7418412)
  (0.625,0.6715080) (0.6875,0.6054732) (0.75,0.5438037) (0.8125,0.4865114) (0.875,0.4335581)
  (0.9375,0.3848622) (1,0.3403037) (1.0625,0.2997310) (1.125,0.2629663) (1.1875,0.2298117)
  (1.25,0.2000542) (1.3125,0.1734710) (1.375,0.1498337) (1.4375,0.1289127) (1.5,0.1104804)
  (1.5625,0.0943145) (1.625,0.0802002) (1.6875,0.0679322) (1.75,0.0573165) (1.8125,0.0481711)
  (1.875,0.0403272) (1.9375,0.0336289) (2,0.0279338) (2.0625,0.0231128) (2.125,0.0190492)
  (2.1875,0.0156389) (2.25,0.0127890) (2.3125,0.0104177) (2.375,0.0084530) (2.4375,0.0068321)
  (2.5,0.0055005) (2.5625,0.0044111) (2.625,0.0035238) (2.6875,0.0028039) (2.75,0.0022224)
  (2.8125,0.0017546) (2.875,0.0013799) (2.9375,0.0010810) (3,0.0008435) (3.0625,0.0006557)
  (3.125,0.0005076) (3.1875,0.0003915) (3.25,0.0003008) (3.3125,0.0002302) (3.375,0.0001754)
  (3.4375,0.0001332) (3.5,0.0001007) (3.5625,0.0000759) (3.625,0.0000570) (3.6875,0.0000426)
  (3.75,0.0000317) (3.8125,0.0000235) (3.875,0.0000174) (3.9375,0.0000128) (4,0.0000094)
  (4.0625,0.0000068) (4.125,0.0000050) (4.1875,0.0000036) (4.25,0.0000026) (4.3125,0.0000019)
  (4.375,0.0000013) (4.4375,0.0000010) (4.5,0.0000007) (4.5625,0.0000005) (4.625,0.0000003)
  (4.6875,0.0000002) (4.75,0.0000002) (4.8125,0.0000001) (4.875,0.0000001) (4.9375,0.0000001)
  (5,0.0000000)%
}
\def\densAt{%
  (0,0.7978846) (0.0625,0.7963277) (0.125,0.7916754) (0.1875,0.7839818) (0.25,0.7733362)
  (0.3125,0.7598612) (0.375,0.7437102) (0.4375,0.7250646) (0.5,0.7041307) (0.5625,0.6811352)
  (0.625,0.6563219) (0.6875,0.6299471) (0.75,0.6022749) (0.8125,0.5735733) (0.875,0.5441100)
  (0.9375,0.5141478) (1,0.4839414) (1.0625,0.4537339) (1.125,0.4237533) (1.1875,0.3942108)
  (1.25,0.3652982) (1.3125,0.3371864) (1.375,0.3100245) (1.4375,0.2839394) (1.5,0.2590352)
  (1.5625,0.2353940) (1.625,0.2130765) (1.6875,0.1921230) (1.75,0.1725546) (1.8125,0.1543752)
  (1.875,0.1375726) (1.9375,0.1221208) (2,0.1079819) (2.0625,0.0951078) (2.125,0.0834420)
  (2.1875,0.0729217) (2.25,0.0634793) (2.3125,0.0550442) (2.375,0.0475438) (2.4375,0.0409053)
  (2.5,0.0350566) (2.5625,0.0299270) (2.625,0.0254484) (2.6875,0.0215556) (2.75,0.0181871)
  (2.8125,0.0152852) (2.875,0.0127962) (2.9375,0.0106708) (3,0.0088637) (3.0625,0.0073339)
  (3.125,0.0060445) (3.1875,0.0049624) (3.25,0.0040581) (3.3125,0.0033057) (3.375,0.0026822)
  (3.4375,0.0021679) (3.5,0.0017454) (3.5625,0.0013997) (3.625,0.0011181) (3.6875,0.0008897)
  (3.75,0.0007052) (3.8125,0.0005568) (3.875,0.0004379) (3.9375,0.0003430) (4,0.0002677)
  (4.0625,0.0002080) (4.125,0.0001611) (4.1875,0.0001242) (4.25,0.0000954) (4.3125,0.0000730)
  (4.375,0.0000557) (4.4375,0.0000423) (4.5,0.0000320) (4.5625,0.0000241) (4.625,0.0000181)
  (4.6875,0.0000135) (4.75,0.0000101) (4.8125,0.0000075) (4.875,0.0000055) (4.9375,0.0000041)
  (5,0.0000030)%
}
\def\densAbove{%
  (0,0.0552479) (0.0625,0.0624819) (0.125,0.0703876) (0.1875,0.0789845) (0.25,0.0882858)
  (0.3125,0.0982978) (0.375,0.1090185) (0.4375,0.1204370) (0.5,0.1325327) (0.5625,0.1452747)
  (0.625,0.1586209) (0.6875,0.1725180) (0.75,0.1869011) (0.8125,0.2016940) (0.875,0.2168091)
  (0.9375,0.2321483) (1,0.2476037) (1.0625,0.2630585) (1.125,0.2783884) (1.1875,0.2934630)
  (1.25,0.3081478) (1.3125,0.3223060) (1.375,0.3358005) (1.4375,0.3484959) (1.5,0.3602613)
  (1.5625,0.3709720) (1.625,0.3805118) (1.6875,0.3887753) (1.75,0.3956697) (1.8125,0.4011163)
  (1.875,0.4050527) (1.9375,0.4074330) (2,0.4082296) (2.0625,0.4074330) (2.125,0.4050527)
  (2.1875,0.4011163) (2.25,0.3956697) (2.3125,0.3887753) (2.375,0.3805118) (2.4375,0.3709720)
  (2.5,0.3602613) (2.5625,0.3484959) (2.625,0.3358005) (2.6875,0.3223060) (2.75,0.3081478)
  (2.8125,0.2934630) (2.875,0.2783884) (2.9375,0.2630585) (3,0.2476037) (3.0625,0.2321483)
  (3.125,0.2168091) (3.1875,0.2016940) (3.25,0.1869011) (3.3125,0.1725180) (3.375,0.1586209)
  (3.4375,0.1452747) (3.5,0.1325327) (3.5625,0.1204370) (3.625,0.1090185) (3.6875,0.0982978)
  (3.75,0.0882858) (3.8125,0.0789845) (3.875,0.0703876) (3.9375,0.0624819) (4,0.0552479)
  (4.0625,0.0486609) (4.125,0.0426922) (4.1875,0.0373096) (4.25,0.0324785) (4.3125,0.0281628)
  (4.375,0.0243253) (4.4375,0.0209288) (4.5,0.0179364) (4.5625,0.0153118) (4.625,0.0130204)
  (4.6875,0.0110287) (4.75,0.0093053) (4.8125,0.0078205) (4.875,0.0065471) (4.9375,0.0054596)
  (5,0.0045350)%
}
\def\countCDF{%
  (-3,0.0013499) (-2.925,0.0017223) (-2.85,0.0021860) (-2.775,0.0027601) (-2.7,0.0034670)
  (-2.625,0.0043324) (-2.55,0.0053861) (-2.475,0.0066618) (-2.4,0.0081975) (-2.325,0.0100360)
  (-2.25,0.0122245) (-2.175,0.0148151) (-2.1,0.0178644) (-2.025,0.0214337) (-1.95,0.0255881)
  (-1.875,0.0303964) (-1.8,0.0359303) (-1.725,0.0422637) (-1.65,0.0494715) (-1.575,0.0576282)
  (-1.5,0.0668072) (-1.425,0.0770786) (-1.35,0.0885080) (-1.275,0.1011546) (-1.2,0.1150697)
  (-1.125,0.1302945) (-1.05,0.1468591) (-0.975,0.1647801) (-0.9,0.1840601) (-0.825,0.2046858)
  (-0.75,0.2266274) (-0.675,0.2498379) (-0.6,0.2742531) (-0.525,0.2997916) (-0.45,0.3263552)
  (-0.375,0.3538302) (-0.3,0.3820886) (-0.225,0.4109896) (-0.15,0.4403823) (-0.075,0.4701074)
  (0,0.5000000) (0.075,0.5298926) (0.15,0.5596177) (0.225,0.5890104) (0.3,0.6179114)
  (0.375,0.6461698) (0.45,0.6736448) (0.525,0.7002084) (0.6,0.7257469) (0.675,0.7501621)
  (0.75,0.7733726) (0.825,0.7953142) (0.9,0.8159399) (0.975,0.8352199) (1.05,0.8531409)
  (1.125,0.8697055) (1.2,0.8849303) (1.275,0.8988454) (1.35,0.9114920) (1.425,0.9229214)
  (1.5,0.9331928) (1.575,0.9423718) (1.65,0.9505285) (1.725,0.9577363) (1.8,0.9640697)
  (1.875,0.9696036) (1.95,0.9744119) (2.025,0.9785663) (2.1,0.9821356) (2.175,0.9851849)
  (2.25,0.9877755) (2.325,0.9899640) (2.4,0.9918025) (2.475,0.9933382) (2.55,0.9946139)
  (2.625,0.9956676) (2.7,0.9965330) (2.775,0.9972399) (2.85,0.9978140) (2.925,0.9982777)
  (3,0.9986501)%
}
\def\gapCorner{%
  (-4,0.2360680) (-3.9,0.2414607) (-3.8,0.2470911) (-3.7,0.2529741) (-3.6,0.2591260)
  (-3.5,0.2655644) (-3.4,0.2723083) (-3.3,0.2793781) (-3.2,0.2867962) (-3.1,0.2945867)
  (-3,0.3027756) (-2.9,0.3113915) (-2.8,0.3204651) (-2.7,0.3300298) (-2.6,0.3401219)
  (-2.5,0.3507811) (-2.4,0.3620499) (-2.3,0.3739751) (-2.2,0.3866069) (-2.1,0.4000000)
  (-2,0.4142136) (-1.9,0.4293114) (-1.8,0.4453624) (-1.7,0.4624405) (-1.6,0.4806248)
  (-1.5,0.5000000) (-1.4,0.5206556) (-1.3,0.5426860) (-1.2,0.5661904) (-1.1,0.5912712)
  (-1,0.6180340) (-0.9,0.6465856) (-0.8,0.6770330) (-0.7,0.7094810) (-0.6,0.7440307)
  (-0.5,0.7807764) (-0.4,0.8198039) (-0.3,0.8611874) (-0.2,0.9049876) (-0.1,0.9512492)
  (0,1.0000000) (0.1,1.0512492) (0.2,1.1049876) (0.3,1.1611874) (0.4,1.2198039)
  (0.5,1.2807764) (0.6,1.3440307) (0.7,1.4094810) (0.8,1.4770330) (0.9,1.5465856)
  (1,1.6180340) (1.1,1.6912712) (1.2,1.7661904) (1.3,1.8426860) (1.4,1.9206556)
  (1.5,2.0000000) (1.6,2.0806248) (1.7,2.1624405) (1.8,2.2453624) (1.9,2.3293114)
  (2,2.4142136) (2.1,2.5000000) (2.2,2.5866069) (2.3,2.6739751) (2.4,2.7620499)
  (2.5,2.8507811) (2.6,2.9401219) (2.7,3.0300298) (2.8,3.1204651) (2.9,3.2113915)
  (3,3.3027756) (3.1,3.3945867) (3.2,3.4867962) (3.3,3.5793781) (3.4,3.6723083)
  (3.5,3.7655644) (3.6,3.8591260) (3.7,3.9529741) (3.8,4.0470911) (3.9,4.1414607)
  (4,4.2360680)%
}
\def\gapSide{%
  (-4,4.2360680) (-3.9,4.1414607) (-3.8,4.0470911) (-3.7,3.9529741) (-3.6,3.8591260)
  (-3.5,3.7655644) (-3.4,3.6723083) (-3.3,3.5793781) (-3.2,3.4867962) (-3.1,3.3945867)
  (-3,3.3027756) (-2.9,3.2113915) (-2.8,3.1204651) (-2.7,3.0300298) (-2.6,2.9401219)
  (-2.5,2.8507811) (-2.4,2.7620499) (-2.3,2.6739751) (-2.2,2.5866069) (-2.1,2.5000000)
  (-2,2.4142136) (-1.9,2.3293114) (-1.8,2.2453624) (-1.7,2.1624405) (-1.6,2.0806248)
  (-1.5,2.0000000) (-1.4,1.9206556) (-1.3,1.8426860) (-1.2,1.7661904) (-1.1,1.6912712)
  (-1,1.6180340) (-0.9,1.5465856) (-0.8,1.4770330) (-0.7,1.4094810) (-0.6,1.3440307)
  (-0.5,1.2807764) (-0.4,1.2198039) (-0.3,1.1611874) (-0.2,1.1049876) (-0.1,1.0512492)
  (0,1.0000000) (0.1,0.9512492) (0.2,0.9049876) (0.3,0.8611874) (0.4,0.8198039)
  (0.5,0.7807764) (0.6,0.7440307) (0.7,0.7094810) (0.8,0.6770330) (0.9,0.6465856)
  (1,0.6180340) (1.1,0.5912712) (1.2,0.5661904) (1.3,0.5426860) (1.4,0.5206556)
  (1.5,0.5000000) (1.6,0.4806248) (1.7,0.4624405) (1.8,0.4453624) (1.9,0.4293114)
  (2,0.4142136) (2.1,0.4000000) (2.2,0.3866069) (2.3,0.3739751) (2.4,0.3620499)
  (2.5,0.3507811) (2.6,0.3401219) (2.7,0.3300298) (2.8,0.3204651) (2.9,0.3113915)
  (3,0.3027756) (3.1,0.2945867) (3.2,0.2867962) (3.3,0.2793781) (3.4,0.2723083)
  (3.5,0.2655644) (3.6,0.2591260) (3.7,0.2529741) (3.8,0.2470911) (3.9,0.2414607)
  (4,0.2360680)%
}
\def\varFraction{%
  (-4,0.0271087) (-3.9,0.0283259) (-3.8,0.0296227) (-3.7,0.0310058) (-3.6,0.0324826)
  (-3.5,0.0340612) (-3.4,0.0357504) (-3.3,0.0375602) (-3.2,0.0395015) (-3.1,0.0415862)
  (-3,0.0438276) (-2.9,0.0462405) (-2.8,0.0488410) (-2.7,0.0516471) (-2.6,0.0546788)
  (-2.5,0.0579579) (-2.4,0.0615088) (-2.3,0.0653583) (-2.2,0.0695359) (-2.1,0.0740741)
  (-2,0.0790086) (-1.9,0.0843783) (-1.8,0.0902258) (-1.7,0.0965969) (-1.6,0.1035411)
  (-1.5,0.1111111) (-1.4,0.1193626) (-1.3,0.1283535) (-1.2,0.1381434) (-1.1,0.1487919)
  (-1,0.1603575) (-0.9,0.1728951) (-0.8,0.1864540) (-0.7,0.2010748) (-0.6,0.2167863)
  (-0.5,0.2336025) (-0.4,0.2515190) (-0.3,0.2705106) (-0.2,0.2905292) (-0.1,0.3115022)
  (0,0.3333333) (0.1,0.3559035) (0.2,0.3790743) (0.3,0.4026920) (0.4,0.4265926)
  (0.5,0.4506080) (0.6,0.4745717) (0.7,0.4983240) (0.8,0.5217172) (0.9,0.5446190)
  (1,0.5669153) (1.1,0.5885111) (1.2,0.6093314) (1.3,0.6293202) (1.4,0.6484393)
  (1.5,0.6666667) (1.6,0.6839943) (1.7,0.7004261) (1.8,0.7159758) (1.9,0.7306648)
  (2,0.7445208) (2.1,0.7575758) (2.2,0.7698646) (2.3,0.7814242) (2.4,0.7922924)
  (2.5,0.8025072) (2.6,0.8121063) (2.7,0.8211264) (2.8,0.8296031) (2.9,0.8375705)
  (3,0.8450613) (3.1,0.8521062) (3.2,0.8587346) (3.3,0.8649739) (3.4,0.8708498)
  (3.5,0.8763866) (3.6,0.8816067) (3.7,0.8865313) (3.8,0.8911798) (3.9,0.8955706)
  (4,0.8997206)%
}
\def\countBars{0/105,1/1584,2/6768,3/11640,4/9351,5/3204,6/410}
\def\sliceCells{0/0/45,0/1/117,0/2/162,0/3/117,0/4/45,1/0/117,1/1/612,1/2/846,1/3/612,1/4/117,2/0/162,2/1/846,2/2/1755,2/3/846,2/4/162,3/0/117,3/1/612,3/2/846,3/3/612,3/4/117,4/0/45,4/1/117,4/2/162,4/3/117,4/4/45}
\setlist[enumerate]{label={\textup{(\roman*)}},leftmargin=2em,itemsep=3pt,topsep=4pt}
\title{\color{ink}\bfseries Corner Laws and Row Fluctuations in Random\\[2pt]Contingency Tables with Exceptional Margins}
\author{Da Wu}
\date{\small December 26, 2026}
\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
Let $X$ be uniform on nonnegative integer matrices with both margins consisting of $h$ copies of $R$ and $n$ copies of $D$, where $D=Cn+O(1)$, $C>0$ and $R/n\to b>0$. Put $a=C+\sqrt{C(1+C)}$. For $h=1$ the corner entry has a geometric limit below $a$ and Gaussian fluctuations about $R-an$ above $a$, with variance asymptotic to $na(1+a)/2$. We give the reflected truncated Gaussian law and a relative-error count in the transition window. For fixed $h\ge2$ and $b>a$, the corner divided by $R-an$ converges to a uniform doubly stochastic matrix.

For $h\to\infty$ with $h=o(n)$ we give a quantitative product approximation. When $b>a$, any fixed number of distinct corner entries divided by $(b-a)n/h$ have independent exponential limits. This contradicts the Gaussian prediction of Dittmer, Lyu and Pak for $h=\lfloor n^\delta\rfloor$, $0<\delta<1/2$. Comparing vectors of line sums with a shared total gives a central limit theorem for the ordinary part of an exceptional row, centered at its finite typical sum. Its variance has order $h$ below $a$, is asymptotic to $na(1+a)$ above $a$, and to $na(1+a)/3$ at the center of the transition. In the rounded supercritical model, centering at $an$ on the $\sqrt n$ scale gives a shifted Gaussian at $\delta=1/2$ and divergence to $-\infty$ for $1/2<\delta<1$.
\end{abstract}
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\medskip
\noindent{\small\textit{Reading guide.} For fixed corners see Sections~\ref{sec:one}--\ref{sec:fixed} and for growing corners Sections~\ref{sec:cost}--\ref{sec:many}. The count is in Section~\ref{sec:count}. The row limit is stated on p.~\pageref{thm:row} and proved in Section~\ref{sec:row}.}
\newpage
\section{The Phase Transition}\label{sec:intro}
In a uniform $N\times N$ contingency table the first row and column have sum $3N$ and all other sums are $N$. How large is the top left entry? Barvinok asked about linear growth of its mean \cite[Question~6.7.2]{BarSurvey}. Ferudun \cite{Fer} proved a linear lower bound. We identify the limiting fraction and its fluctuations.

Let $X$ be uniform over all $(h+n)\times(h+n)$ matrices of nonnegative integers with both margins
\[
 (\underbrace{R,\ldots,R}_{h},\underbrace{D,\ldots,D}_{n}),
 \qquad D=Cn+O(1),\quad C>0,\quad R/n\longrightarrow b\in(0,\infty).
\]
Here $R,D,h$ are positive integers, $h=o(n)$, and $n\to\infty$. We call the first $h$ rows and columns exceptional. Write $Y$ for their $h\times h$ intersection, the \emph{corner}. The two adjacent rectangles are the \emph{sides}, and the remaining $n\times n$ square is the \emph{bulk}. Put
\begin{equation}\label{eq:constants}
 q(u)=\frac{u}{1+u},\quad v(u)=u(1+u),\quad
 a=C+\sqrt{C(1+C)},\quad \sigma^2=\frac{v(a)}{2}.
\end{equation}
Thus $q(a)^2=q(C)$. Write $m=R-an$ throughout. For $D=\lfloor Cn\rfloor$ and $R=\lfloor BCn\rfloor$ we have $b=BC$ and $a=CB_c$ with $B_c=1+\sqrt{1+1/C}$. We use $\Geom(u)$ for the law with mean $u$ and tail $q(u)^k$ at integers $k\ge0$. For $b<a$ define $x_b$ by $q(x_b)=q(b)^2/q(C)$. Thus for $b=BC$, $x_b=B^2(1+C)/[(B_c-B)(B+B_c-2)]$.

\subsection{One Exceptional Row and Column}
For $h=1$ the two sides have the same sum $S=R-X_{11}$. Let $G\sim N(0,\sigma^2)$.
\begin{theorem}[One Exceptional Pair]\label{thm:one}
For $h=1$ the following limits hold, with convergence of all fixed nonnegative integer moments of the displayed variables.
\begin{enumerate}
\item If $b<a$, then $X_{11}\to\Geom(x_b)$ in total variation.
\item If $m/\sqrt n\to s\in\R$, then
\[
 X_{11}/\sqrt n\ \Rightarrow\ \Law(s-G\mid G\le s).
\]
\item If $m/\sqrt n\to+\infty$, then
\[
 \frac{X_{11}-m}{\sqrt n}=-\frac{S-an}{\sqrt n}\ \Rightarrow\ N(0,\sigma^2).
\]
\item If $b=a$ and $m/\sqrt n\to-\infty$, then
$|m|X_{11}/(n\sigma^2)\Rightarrow\Exp(1)$, of mean one.
\end{enumerate}
\end{theorem}
\noindent\textit{Proof idea.}
At $S=t$ each side has $\binom{n+t-1}{n-1}$ possible compositions. The squared count is multiplied by the inverse geometric weight of a bulk completion, which supplies $q(D/n)^t$ up to a constant, and by the averaged bulk probability. Lemma~\ref{lem:stability} shows that this last factor is relatively constant on every window of width $O(\sqrt n)$. The curvature of the \emph{squared} composition count gives the variance. The constraint $t\le R$ truncates the Gaussian in the transition window. Section~\ref{sec:one} gives the proof.

\smallskip\noindent\textit{Consequence.}
In Barvinok's example take $n=N-1$, $D=N$, $R=3N$. Then $a=1+\sqrt2$ and
\[
 \frac{\E X_{11}}{N}\longrightarrow 2-\sqrt2,\qquad
 \frac{X_{11}-(2-\sqrt2)N}{\sqrt N}\Rightarrow
 N\!\left(0,\frac{4+3\sqrt2}{2}\right).
\]
\newpage
\subsection*{The Cutoff and the Number of Tables}
The supercritical variance coefficient $\sigma^2$ is half the prediction obtained by extending \cite[Conjecture~3.1]{DLP} to $h=1$ as proposed in \cite[\S9.2]{DLP}. When $m=o(\sqrt n)$, the cutoff changes the law again. Then $X_{11}/\sqrt n\Rightarrow |G|$ and $\Var(S)/n\to(1-2/\pi)\sigma^2$.

The cutoff also controls the count. Write $N_n(R)$ for the number of tables with the stated margins when $h=1$, holding $D$ fixed. For integers $0\le R'\le R$, subtracting $R-R'$ from the corner of a table with $S\le R'$ is a bijection onto the tables counted by $N_n(R')$. Thus
\[
 \frac{N_n(R')}{N_n(R)}=\Prob_R(S\le R'),
 \qquad
 1-\frac{N_n(R-1)}{N_n(R)}=\Prob_R(X_{11}=0).
\]
The subscript indicates the exceptional margin. In particular, a change of one unit in the margin measures a point probability.

Let $\phi$ and $\Phi$ be the standard normal density and distribution function. Put $R_+=\lfloor b_+n\rfloor$ for any fixed $b_+>a$. When $(R-an)/(\sigma\sqrt n)\to r\in\R$, Theorem~\ref{thm:one} and Corollary~\ref{cor:count} give
\[
 \frac{X_{11}}{\sigma\sqrt n}\Rightarrow L_r,\qquad
 \frac{N_n(R)}{N_n(R_+)}\longrightarrow\Phi(r),\qquad
 \frac{dL_r}{dt}=\frac{\phi(t-r)}{\Phi(r)}\one_{\{t\ge0\}}=:f_r(t).
\]
Figure~\ref{fig:cut} shows both limits. At $r=0$ the cutoff retains half of the Gaussian mass. The count ratio tends to $1/2$ and the rescaled corner converges to a half-normal law.

\begin{illustration}{fig:cut}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=1.14cm,y=2.08cm]
\node[head] at (2.5,1.91) {Corner density $f_r(t)$};
\foreach \y in {0.5,1,1.5}{\draw[level] (0,\y)--(5,\y);
\node[left] at (0,\y) {$\y$};}
\draw[axis] (0,1.65)--(0,0)--(5.05,0);
\foreach \x in {0,1,2,3,4,5}{\draw[axis] (\x,0)--++(0,-.04) node[below] {$\x$};}
\draw[third] plot coordinates {\densBelow};
\draw[trace] plot coordinates {\densAt};
\draw[second] plot coordinates {\densAbove};
\foreach \sty/\y/\r in {third/1.38/-1,trace/1.12/0,second/.86/2}{
 \draw[\sty] (2.83,\y)--(3.5,\y);
 \node[right] at (3.53,\y) {$r=\r$};}
\node at (2.5,-.43) {$t$};
\end{scope}
\begin{scope}[shift={(10.72,0)},x=.95cm,y=3.43cm]
\node[head] at (0,1.158) {Count ratio $\Phi(r)$};
\foreach \y in {.5,1}{\draw[level] (-3,\y)--(3,\y);}
\node[left] at (-3,.5) {$1/2$};
\node[left] at (-3,1) {$1$};
\draw[axis] (-3,1)--(-3,0)--(3,0);
\foreach \x in {-3,-2,-1,0,1,2,3}{\draw[axis] (\x,0)--++(0,-.024) node[below] {$\x$};}
\draw[steel,densely dotted] (0,0)--(0,.5);
\draw[trace] plot coordinates {\countCDF};
\fill[amber] (0,.5) circle (2pt);
\node at (0,-.26) {$r$};
\end{scope}
\end{tikzpicture}
\figtext{One exceptional pair. The count ratio on the right normalizes the limiting density on the left. The three curves correspond to cutoffs one standard deviation below the saddle point, at the saddle point and two standard deviations above it. All curves are calculated from the limiting formulas.}
\end{illustration}

For adjacent counts the first correction is also explicit. At the center,
\[
 \sqrt n\left(1-\frac{N_n(R-1)}{N_n(R)}\right)
 \longrightarrow \frac{1}{\sigma}\sqrt{\frac{2}{\pi}} .
\]
These relative comparisons are sensitive to errors that disappear in a logarithmic count. Section~\ref{sec:count} gives an absolute asymptotic formula, including the contribution of the ordinary square.

\newpage
\subsection{A Growing Number of Exceptional Lines}
Use the positive solution $(x,y,z)$ of
\begin{equation}\label{eq:block}
 hx+ny=R,\qquad hy+nz=D,\qquad q(x)q(z)=q(y)^2 .
\end{equation}
These are the three means of the typical table (Section~\ref{sec:bulk}). They depend on $n$ and need not equal the expectations under the uniform law. Let $Q$ be the law of independent geometric entries of means $x,y,z$ on the corner, sides and bulk, respectively. Write $P$ for the law of $X$ and use subscripts for restrictions to coordinates. For probability laws we take $\TV(P,Q)=\sup_E|P(E)-Q(E)|$.

\begin{theorem}[Growing Corner]\label{thm:many}
Assume $h\to\infty$ and $h=o(n)$. For any deterministic selection $I$ of $k_c$ distinct corner cells and $k_o$ other distinct cells, including patterns with shared rows or columns,
\begin{equation}\label{eq:TV}
 \TV(P_I,Q_I)\le K\left(\frac{k_c\log(h+1)}h+
                    \frac{k_o\log n}{n}\right)^{1/2}.
\end{equation}
Here $K$ may depend on $b,C$ and the bound holds for all sufficiently large $n$. In particular, any fixed number of distinct corner cells have the following joint limits.
\begin{enumerate}
\item For $b<a$, the cells converge to independent $\Geom(x_b)$ variables.
\item For $b>a$, divide each cell by $(b-a)n/h$ to obtain independent $\Exp(1)$ limits.
\item For $b=a$, divide each cell by $x$ to obtain independent $\Exp(1)$ limits. If $m/\sqrt{nh}\to s\in\R$ then
\begin{equation}\label{eq:cross}
 x\sqrt{h/n}\ \longrightarrow\ u(s)=\frac{s+\sqrt{s^2+2v(a)}}2 .
\end{equation}
\end{enumerate}
In all three cases, selected side and bulk cells of fixed number have independent geometric limits of means $\min(b,a)$ and $C$, independent of the corner limits.
\end{theorem}
\noindent\textit{Proof idea.}
A bound of order $n\log n$ on the full conditioning cost is too large when $h^2\le n$. Lemma~\ref{lem:cost} first factors out the cost of the ordinary square and the long side sums. We leave one row and one column of the corner unobserved. These $2h-1$ variables can realize distinct nearby margin vectors for a lower bound and can be recovered from those vectors for an upper bound. The shared factors cancel in the conditional density. Lemma~\ref{lem:entropy} distributes the remaining relative entropy over selected entries. Section~\ref{sec:many} finishes the proof.

\smallskip\noindent\textit{Consequence.}
For $R=\lfloor BCn\rfloor$, $D=\lfloor Cn\rfloor$, $h=\lfloor n^\delta\rfloor$ and $B>B_c$ the leading law is the same for every $0<\delta<1$, including $\delta=1/2$. In particular
\[
 \Prob\{X_{11}> 2C(B-B_c)n^{1-\delta}\}\longrightarrow e^{-2}.
\]
The normal limit proposed in \cite[Conjecture~3.2]{DLP} for $0<\delta<1/2$ would make this probability tend to zero, since the proposed fluctuations are of order $n^{(1-\delta)/2}$. A direct $2\times2$ switching argument in Section~\ref{sec:switch} already rules out concentration on that scale. At $B=B_c$ with the indicated rounding, the corner scale is $\sigma\sqrt{n/h}$. Corollary~\ref{cor:cov} quantifies the cancellation of variances along one row. Corollary~\ref{cor:center} treats the centering in \cite[Conjecture~3.1]{DLP}.

\newpage
\subsection{The Fixed-Dimensional Transition}
Let $r_i(W),c_j(W)$ denote the row and column sums of a matrix $W$. Write $T_i$ for the sum of side entries in exceptional row $i$, and $U_j$ for that in exceptional column $j$. Thus $T_i=R-r_i(Y)$ and $U_j=R-c_j(Y)$. Let $\Birk_h$ be the polytope of nonnegative real $h\times h$ matrices with every row and column sum equal to one. Uniform measure on it means normalized volume on its affine hull.

\begin{theorem}[Fixed Corner]\label{thm:fixed}
Fix an integer $h\ge2$.
\begin{enumerate}
\item For $b<a$, the whole corner converges in total variation to $h^2$ independent $\Geom(x_b)$ variables. If $b=a$ and $m/\sqrt n\to-\infty$, multiply each entry by $|m|/(n\sigma^2)$ to obtain independent $\Exp(1)$ limits.
\item If $m/\sqrt n\to s\in\R$, then $Y/\sqrt n$ converges in law to the density on the nonnegative orthant proportional to
\begin{equation}\label{eq:density}
 \exp\left[-\frac{\sum_i(r_i(W)-s)^2+\sum_j(c_j(W)-s)^2}{2v(a)}\right].
\end{equation}
\item If $m/\sqrt n\to+\infty$, then jointly
\[
 \left(\frac{Y}{m},\frac{T-an\one}{\sqrt n},\frac{U-an\one}{\sqrt n}\right)
 \ \Rightarrow\ (W,L,M).
\]
Here $W$ is uniform on $\Birk_h$ and independent of $(L,M)$, a centered Gaussian with covariance $v(a)$ times the identity on the hyperplane
$\mathcal H=\{(\ell,d)\in\R^{2h}:\sum_i\ell_i=\sum_j d_j\}$.
\end{enumerate}
All these convergences hold for mixed moments of every fixed order as well.
\end{theorem}
\noindent\textit{Proof idea.}
Lemma~\ref{lem:stability} works for any fixed number of side compositions. In the transition window we sum directly over the $h^2$ entries. Above it we use the $2h-1$ free side sums and the $(h-1)^2$ free corner entries as lattice coordinates of different scales. The two factors in the limit separate. See Section~\ref{sec:fixed}.

\smallskip\noindent\textit{Consequence.}
Figure~\ref{fig:blocks} compares the three corner laws. For $h=2$ and $m/\sqrt n\to\infty$, the limit of $Y/m$ is
$\left(\begin{smallmatrix}V&1-V\\1-V&V\end{smallmatrix}\right)$ with $V$ uniform on $[0,1]$.
In case (iii), projection onto $\mathcal H$ gives $\Var(T_i)/n\to v(a)(1-1/(2h))$ for each fixed $h$. This recovers the singleton factor at $h=1$ and distinguishes the fluctuation of a line sum from that of an individual cell.

\begin{illustration}{fig:blocks}
\begin{tikzpicture}[font=\small]
\foreach \x/\h/\lab in {0/0.52/{One pair},4.6/0.88/{Two pairs},9.2/1.35/{Growing corner}}{
 \begin{scope}[shift={(\x,0)}]
 \fill[ink!6] (0,0) rectangle (3.1,-2.4);
 \fill[teal!17] (0,0) rectangle (3.1,-\h);
 \fill[teal!17] (0,0) rectangle (\h,-2.4);
 \fill[amber!32] (0,0) rectangle (\h,-\h);
 \draw[ink] (0,0) rectangle (3.1,-2.4) (\h,0)--(\h,-2.4) (0,-\h)--(3.1,-\h);
 \node[head] at (1.55,.36) {\lab};
 \node[amber] at (\h/2,-\h/2) {$Y$};
 \node[teal] at ({(3.1+\h)/2},-\h/2) {$T$};
 \node[teal] at (\h/2,{-(2.4+\h)/2}) {$U$};
 \node[ink] at ({(3.1+\h)/2},{-(2.4+\h)/2}) {bulk};
 \end{scope}
}
\node at (1.55,-2.8) {$Y_{11}/m\to1$};
\node at (6.15,-2.8) {$Y_{11}/m\Rightarrow{\mathrm{Unif}}[0,1]$};
\node at (10.75,-2.8) {$hY_{11}/m\Rightarrow\Exp(1)$};
\end{tikzpicture}
\figtext{Supercritical limits of the corner entry for $b>a$. The panels show $h=1$, $h=2$ and $h\to\infty$ with $h=o(n)$. The two side rectangles have line sums $T$ and $U$. The block sizes are schematic. For one pair the fluctuations occur on the smaller scale $\sqrt n$.}
\end{illustration}

\newpage
\subsection{A Central Limit Theorem for Side Sums}
The sum of an entire exceptional row is fixed. Its part in the ordinary columns,
$T_i=\sum_{j=1}^n X_{i,h+j}$, can fluctuate. In the notation of \cite[Conjecture~3.1]{DLP}, $S_{n,\delta}(B,C)=T_1$. By \eqref{eq:block},
\[
 T_i-ny=-\big(r_i(Y)-hx\big).
\]
The same fluctuation can be read from a row of length $n$ or a row of length $h$. Define
\begin{equation*}
 \mu=ny=R-hx,\qquad s_y^2=nv(y),\qquad s_x^2=hv(x),\qquad
 d_n^2=\left(\frac{1}{s_y^2}+\frac{1}{s_x^2}\right)^{-1}.
\end{equation*}
Let $\mathcal D_{\mu,d}$ assign mass proportional to $e^{-(l-\mu)^2/(2d^2)}$ to $l\in\mathbb Z$.

\begin{theorem}[Fluctuations of Side Sums]\label{thm:row}
Suppose $h\to\infty$ and $h=o(n)$. Fix $k$ and select $k$ distinct sums deterministically from $T_1,\ldots,T_h,U_1,\ldots,U_h$. Their joint law has total variation distance $o(1)$ from $\mathcal D_{\mu,d_n}^{\otimes k}$. In particular
\[
 \frac{T_1-ny}{d_n}\Rightarrow N(0,1),\qquad
 \E T_1=ny+o(d_n),\qquad \Var(T_1)\sim d_n^2 .
\]
The selected sums converge jointly to independent standard normals after subtracting either $\mu$ or their true means and dividing by $d_n$. Joint moments of total degree at most two converge as well.
\end{theorem}
\noindent\textit{Proof idea.}
Conditional on all side sums, the two squares have separate margin constraints. Lemmas~\ref{lem:allscale}--\ref{lem:tilt} give a quadratic bound for the corner, even when $x$ grows faster than any power of $h$. Lemma~\ref{lem:avgsharp} identifies the bulk cost to within $o(h)$ in its logarithm. The two remaining quadratic costs add. We keep the equality $\sum T_i=\sum U_j$ when summing the weights, then use entropy to pass from an error $o(h)$ for the entire vector to $o(1)$ for fixed selections. Section~\ref{sec:row} gives the proof.

\smallskip\noindent\textit{Consequence.}
The variance scale changes at the threshold. Substituting Lemma~\ref{lem:means} gives the following equivalents, with $u(s)$ as in \eqref{eq:cross}.
\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}ll@{}}
\toprule
Regime & Asymptotic variance of $T_1$\\
\midrule
$b<a$ & $h\,v(x_b)$\\
$m/\sqrt{nh}\to s\in\R$ & $n\,v(a)u(s)^2/(v(a)+u(s)^2)$\\
$b>a$ & $n\,v(a)$\\
\bottomrule
\end{tabular}
\end{center}
At $s=0$ the coefficient is $v(a)/3$. Above the threshold the variance proposed in \cite[Conjecture~3.1]{DLP} is correct. With the original centering, however, the Gaussian is shifted at $\delta=1/2$ and the statistic diverges for $\delta>1/2$. Corollary~\ref{cor:center} gives the full comparison. Corollary~\ref{cor:rowmom} gives a local limit for one sum using a midpoint inequality.

\newpage
\subsection*{Reading the Critical Window}
The two parts of an exceptional row have a fixed sum. A deviation of size $t$ from $\mu$ in the side forces a deviation of size $-t$ in the corner. The two quadratic terms in the weight are
\[
 \frac{t^2}{2nv(y)}+\frac{t^2}{2hv(x)}=\frac{t^2}{2d_n^2}.
\]
Recovering these terms after imposing the other margins is the main point of Section~\ref{sec:row}. In particular, a product approximation for a handful of entries alone cannot give the variance of the sum.

Suppose $h\to\infty$, $h=o(n)$ and $(R-an)/(\sigma\sqrt{nh})\to r$. Set
$w=(r+\sqrt{r^2+4})/2$. Since $w-1/w=r$, \eqref{eq:cross} gives
\[
 \frac{R-\mu}{\sigma\sqrt{nh}}\to w,\qquad
 \frac{an-\mu}{\sigma\sqrt{nh}}\to \frac1w,\qquad
 \frac{\Var(T_1)}{n v(a)}\to\frac{w^2}{2+w^2}.
\]
At $r=0$ the corner contributes $hv(x)\sim nv(a)/2$, while $nv(y)\sim nv(a)$. Combining these two variances gives the factor $1/3$ in Figure~\ref{fig:window}.

\begin{illustration}{fig:window}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.71cm,y=.77cm]
\node[head] at (0,4.96) {Two displacements};
\foreach \y in {1,2,3,4}{\draw[level] (-4,\y)--(4,\y);
\node[left] at (-4,\y) {$\y$};}
\draw[axis] (-4,4.35)--(-4,0)--(4,0);
\foreach \x in {-4,-2,0,2,4}{\draw[axis] (\x,0)--++(0,-.09) node[below] {$\x$};}
\draw[steel,densely dotted] (0,0)--(0,4.3);
\draw[trace] plot coordinates {\gapCorner};
\draw[second] plot coordinates {\gapSide};
\node[fill=white,text=teal,inner sep=1.5pt] at (-1.81,3.62) {$1/w$};
\node[fill=white,text=ink,inner sep=1.5pt] at (2,3.62) {$w$};
\fill[amber] (0,1) circle (2pt);
\node at (0,-1.09) {$r$};
\end{scope}
\begin{scope}[shift={(7.85,0)},x=.71cm,y=3.35cm]
\node[head] at (0,1.14) {Fraction of $nv(a)$};
\foreach \y/\lab in {0.333333/{1/3},0.666667/{2/3},1/1}{
 \draw[level] (-4,\y)--(4,\y);
 \node[left] at (-4,\y) {$\lab$};}
\draw[axis] (-4,1)--(-4,0)--(4,0);
\foreach \x in {-4,-2,0,2,4}{\draw[axis] (\x,0)--++(0,-.022) node[below] {$\x$};}
\draw[steel,densely dotted] (0,0)--(0,1);
\draw[trace] plot coordinates {\varFraction};
\fill[amber] (0,.3333333) circle (2pt);
\node[ink,fill=white,inner sep=1.6pt] at (-1.9,.78) {$w^2/(2+w^2)$};
\node at (0,-.25) {$r$};
\end{scope}
\end{tikzpicture}
\figtext{Limiting formulas in the growing critical window. On the left, $w$ measures $R-\mu$ (solid) and $1/w$ measures $an-\mu$ (dashed), both in units of $\sigma\sqrt{nh}$. On the right, the limiting variance fraction increases from zero to one as $r$ ranges over the real line.}
\end{illustration}

\noindent\textit{A numerical example.}
Let $C=1$, $h=\lfloor\sqrt n\rfloor$ and $R=\lfloor bn\rfloor$. Then $a=1+\sqrt2$ and $v(a)=4+3\sqrt2$. The following values come from Theorem~\ref{thm:row} and Corollary~\ref{cor:center}.
\begin{center}
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}lll@{}}
\toprule
$b$ & Displacement of $\mu$ & Variance equivalent\\
\midrule
$2$ & $\mu-2n\sim-8h$ & $72h$\\
$1+\sqrt2$ & $\mu-an\sim-\sigma\sqrt{nh}$ & $nv(a)/3$\\
$3$ & $\mu-an\sim-\chi h$, $\chi\simeq 12.0104$ & $nv(a)$\\
\bottomrule
\end{tabular}
\end{center}
For $b=3$, centering at $an$ places the limiting mean more than four standard deviations below zero. The shift persists even though $T_1/n$ converges to $a$.

\newpage
\subsection{Relation to Earlier Results}\label{sec:history}
\noindent\textit{One exceptional pair.}
Barvinok \cite[\S1.6]{Bar} found the large corner of the deterministic entropy maximizer. His question about the expectation under the uniform law \cite[Question~6.7.2]{BarSurvey} requires a separate probabilistic argument. For one exceptional pair, Ferudun \cite[Theorem~1 and Corollary~4]{Fer} obtained a finite switching bound and, in our notation,
\[
 \liminf_{n\to\infty}\frac{\E X_{11}}{n}\ge b-a .
\]
This establishes linear growth throughout $b>a$. Theorem~\ref{thm:one} gives equality in the limit, the fluctuation law with its variance, and the transition as the margin varies. Dittmer \cite[\S6.3, Theorem~6.4.2]{Ditt} had derived geometric and Gaussian regimes under low-correlation assumptions. Dittmer, Lyu and Pak \cite[\S9.2]{DLP} also proposed the Gaussian form. The matching of the two side totals determines the variance without assumptions on correlations.

\smallskip\noindent\textit{Which block sizes were covered?}
In \cite[(2.1)]{DLP}, $h=\lfloor n^\delta\rfloor$, $R=\lfloor BCn\rfloor$ and $D=\lfloor Cn\rfloor$. The geometric parameter there is the mean, and their total variation distance is twice our supremum over events. Off criticality their Theorem~2.1 gives the corner approximation for $1/2<\delta<1$ and the side approximation for $0<\delta<1$. The bulk estimate includes $\delta=0$. Their Theorem~6.1 compares products of entries with products of independent geometric variables at the finite typical means. The extended version \cite[Theorem~A.3 and (A.1)]{DLP} states a comparison for a fixed vector. Its exponent for a pattern meeting the corner is $\delta-1/2$. Thus for $\delta>1/2$ the supercritical exponential limit already follows from that comparison, as does the critical limit with the corresponding asymptotic for $x$.

Lyu and Mukherjee \cite[Theorem~1.27 and Remark~1.28]{LM} compare a mixture of entry distributions to the corresponding tilts. Their integer estimate allows non-tame margins. Within a constant block the mixture equals a single marginal by symmetry. Proposition~7.3 of \cite{LM} describes the transition of the typical table. For the random corner the two error bounds for a single cell have the following orders, up to constants.
\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lll@{}}
\toprule
Comparison with $\Geom(x)$ & Upper bound & Sufficient growth\\
\midrule
Mixture estimate \cite{LM} & $\sqrt{n\log n}/h$ & $h/\sqrt{n\log n}\to\infty$\\
Theorem~\ref{thm:many} & $\sqrt{\log(h+1)/h}$ & $h\to\infty$\\
\bottomrule
\end{tabular}
\end{center}
Both rows concern $h=o(n)$. The improvement comes from measuring the cost of conditioning the corner after accounting for the ordinary square. In particular, \eqref{eq:TV} tends to zero even for $h=\lfloor\log\log n\rfloor$. It also permits $k_c=o(h/\log(h+1))$ corner entries and $k_o=o(n/\log n)$ other entries simultaneously.

Theorems~\ref{thm:one} and~\ref{thm:many} give the transition for $0\le\delta\le1/2$ asked for in \cite[\S4.2, Problem~4 in print, Problem~1 in the preprint]{Survey}. This includes the separate cases $B=B_c$ and $\delta=1/2$ discussed in \cite[\S9.4]{DLP}. The direct switch of Section~\ref{sec:switch} explains why the proposed concentration of a single corner entry fails already for two exceptional pairs.

\newpage
\subsection{From Entries to Row Sums and Counts}
\noindent\textit{Uniform and non-uniform margins.}
For integer tables with common margin $Cn$ and integer $C\ge2$, the joint entry and moment results in \cite[Theorems~1.1, 1.2 and 1.4]{Wu} give a benchmark for the effect of conditioning. The questions raised in \cite[\S1.3]{Wu} concern unequal-margin moments and the fluctuations of partial rows. Here the partial row has two sources of variation. Its length is $n$, but it can fluctuate only as much as the complementary row of length $h$ permits. This explains why the new variance formula involves both $x$ and $y$.

For binary tables with two margin values, \cite[Theorems~1.2 and~1.4]{WuBin} gives Bernoulli approximations for entries and for row segments under size restrictions. The distinction between the models is visible in the supercritical corner. The binary cap bounds the mass a row can place there by $h$, whereas in our model the expected mass is asymptotic to $(b-a)n$.

\smallskip\noindent\textit{Two orders of limits.}
Chatterjee, Diaconis and Sly \cite[Theorems~1 and~4]{CDS} proved exponential limits for scaled entries of a uniform doubly stochastic matrix as the dimension grows. For $b>a$, taking $n\to\infty$ first in Theorem~\ref{thm:fixed}(iii) and then $h\to\infty$ gives the same one-cell limit for $hY_{11}/m$ as Theorem~\ref{thm:many}(ii). A simultaneous limit requires control of the random margins of the corner. The cost estimate in Lemma~\ref{lem:cost} provides this control.

\smallskip\noindent\textit{Line sums and moments.}
For $1/2<\delta<1$ and $B\ne B_c$, Dittmer, Lyu and Pak \cite[Theorem~2.3]{DLP} proved $T_1/n\to\min(b,a)$ almost surely. Their Theorem~2.2 includes the supercritical first-moment limit for the corner in this range. Section~\ref{sec:rates} below explains how the finite centering affects some of the stated error terms. Theorem~\ref{thm:row} identifies fluctuations even when $h$ grows more slowly than any positive power of $n$. In particular its statement about the true mean follows from a separate second-moment bound after the distributional comparison.

A central limit theorem for linear statistics of conditioned Poisson tables was obtained by Duan, Lyu and Powell \cite[Theorem~2.10]{Duan}. For equal Poisson parameters the conditional mass of a table $(x_{ij})$ is proportional to $\prod_{ij}(x_{ij}!)^{-1}$. In the present problem every feasible table has the same mass. We compare the probabilities of whole margin vectors under a product of geometric laws.

The midpoint inequality of Leake and Mohammadi Yekta \cite[Theorem~1.4]{LY} supplies log-concavity for Corollaries~\ref{cor:mom}, \ref{cor:cov} and~\ref{cor:rowmom}. The four main theorems, the comparison of centerings and the enumeration formulas are independent of this input.

\smallskip\noindent\textit{Counting.}
Lyu and Pak \cite[Theorems~2.1 and~2.2]{LP} compare logarithmic counts with the independence heuristic. The binary counterpart is studied in \cite{WuBinCount}. For $b<a$ the typical entries are bounded above and away from zero, so the estimates of Barvinok and Hartigan \cite{BH} already give the fixed-sample limits and the subcritical singleton count. Section~\ref{sec:count} gives a relative-error formula through the transition, addressing the question in \cite[\S1.1]{BH} for one exceptional pair. We also correct the determinant calculation in \cite[(2.20)]{WuNote}.

\newpage
\section{Uniform Estimates for the Ordinary Square}\label{sec:bulk}
Set $g(u)=(1+u)\log(1+u)-u\log u$ with $g(0)=0$ and natural logarithms. For prescribed positive compatible margins the \emph{typical table} $Z$ maximizes $\sum g(Z_{ij})$ over the real transportation polytope. Existence follows by compactness, uniqueness by strict concavity. The product of the two margins divided by the total gives a positive feasible table. A segment toward it excludes a zero entry at the maximum since $g'(0+)=+\infty$. The multiplier equations give
\begin{equation}\label{eq:logits}
 \log q(Z_{ij})=\alpha_i+\beta_j .
\end{equation}
Conversely these equations characterize the maximizer among positive feasible tables. Under independent geometrics of means $Z_{ij}$, every integer table with those margins has probability $\exp(-\sum g(Z_{ij}))$, by \eqref{eq:logits} and the fixed line sums. This explains the uniform conditional law.

In this section the matrix size is $n\times n$. Let $A$ send the vectorized table to all row sums followed by the first $n-1$ column sums. Put $d=2n-1$ and
\[
 V_Z=A\operatorname{diag}(v(Z_{ij}))A^\top,\qquad
 \Gm(Z)=(2\pi)^{-d/2}(\det V_Z)^{-1/2}.
\]
The rows of $A$ are independent, as is seen first on the last column of the table. A scalar denotes a constant array of means. Let $p_Z(r,c)$ be the probability of the full margins $(r,c)$ for these independent entries. Infeasible integer margins have probability zero. Compatible means the two totals agree. Constants in the next estimates are uniform over any specified compact interval of means in $(0,\infty)$.

\subsection{Fourier Bounds of Barvinok and Hartigan}
Use variables $\theta=(s_1,\dots,s_n,t_1,\dots,t_{n-1})$ and $t_n=0$. Let
\[
 F_Z(\theta)=\prod_{i,j}\{1+Z_{ij}-Z_{ij}e^{\mathrm i(s_i+t_j)}\}^{-1},
 \qquad d\omega=(2\pi)^{-d}\,d\theta .
\]
For a typical table with entries in the specified interval and integer margins $(r,c)$, the following consequences of \cite[Corollary~2.2, Theorems~6.1 and~7.1, \S8.1]{BH} will be used.
\begin{align}
 p_Z(r,c)&\asymp\Gm(Z),\qquad
 \int_{[-\pi,\pi]^d}|F_Z|\,d\omega\le K\Gm(Z),\label{eq:bh}\\
 \int_{\|\theta\|_\infty>K\log n/\sqrt n}|F_Z|\,d\omega
 &\le K_J n^{-J}\Gm(Z) \quad (J>0).\label{eq:tail}
\end{align}
The second integral is restricted to the same cube. To check conventions, the phase in \cite{BH} centers $F_Z$ at its prescribed margins and has unit modulus. Their quadratic form on $t_n=0$ is $\theta^\top V_Z\theta/2$. Their Gaussian integral $\Xi$, divided by $(2\pi)^d$, equals $\Gm(Z)$. For entries in $[l,u]\subset(0,\infty)$ take $\tau=u$ and a smoothness parameter in $(0,\min(1,l/u,u))$. The size conditions and polynomial upper bound on $\tau$ hold eventually. In Theorem~6.1 the correction exponents are bounded, so taking a sufficiently small constant error gives comparison in both directions. The integral of the modulus on the central box is $O(\Gm(Z))$ by Theorem~6.1. If $I$ is the full absolute integral, Theorem~7.1 bounds the complement by $O_J(n^{-J})I$. Moving this term to the left gives \eqref{eq:bh}--\eqref{eq:tail}. The choice $t_n=0$ avoids a volume factor from an orthogonal hyperplane.

\smallskip\noindent\textit{A consequence for bounded means.}
For later use suppose the \emph{full} table of size $N=n+h$ satisfies these compact bounds. For a bounded number of cells $I$ and nonnegative integer values $w$, $P_I(w)/Q_I(w)$ is the ratio of two inversion integrals over the full Fourier cube. To obtain the integrand in the numerator, multiply the integrand for the prescribed margins in the denominator by
\[
 \prod_{(i,j)\in I} e^{\mathrm i w_{ij}(s_i+t_j)}
 \big(1+Z_{ij}-Z_{ij}e^{\mathrm i(s_i+t_j)}\big).
\]
This is bounded independently of $w,N$ for bounded $|I|$, and tends to one uniformly on the central box for bounded $w$. Equations~\eqref{eq:bh}--\eqref{eq:tail} with $N$ in place of $n$ show that the ratio is bounded everywhere and tends to one for bounded $w$. Uniform geometric tails then give convergence in total variation and of all fixed mixed moments whenever the selected means converge. Lemma~\ref{lem:means} verifies these hypotheses when $b<a$. For $b\ge a$, we use \eqref{eq:bh}--\eqref{eq:tail} only on the ordinary square. The estimates for growing corner means in Section~\ref{sec:row} use the full enumeration theorem of \cite{BH}.

\subsection{Completion Probabilities}
\begin{lemma}[Upper and Lower Bounds]\label{lem:completion}
Let $z$ range over a fixed compact interval in $(0,\infty)$. For all sufficiently large $n$ and every compatible integer pair $(r,c)$,
\begin{equation}\label{eq:sup}
 p_z(r,c)\le K\Gm(z).
\end{equation}
Set $d_i'=r_i-nz$, $e_j'=c_j-nz$ and $L=\sum_i(d_i')^2+\sum_j(e_j')^2$. For some fixed $\epsilon>0$, if all deviations are at most $\epsilon n$ in absolute value, then
\begin{equation}\label{eq:lower}
 p_z(r,c)\ge \Gm(z)\exp\{-K(1+L/n)\}.
\end{equation}
\end{lemma}
\begin{proof}
For the upper bound round down to $z_-=\lfloor nz\rfloor/n$. Each factor of $|F_z|$ is $[1+2v(z)(1-\cos(s_i+t_j))]^{-1/2}$, decreasing in $z$. The constant array of mean $z_-$ has integer margins. By inversion and \eqref{eq:bh} the bound follows since
$\Gm(z_-)/\Gm(z)=(v(z)/v(z_-))^{d/2}=O(1)$.

For the lower bound, let $w=\sum_i d_i'=\sum_j e_j'$ and form
\begin{equation}\label{eq:lift}
 H_{ij}=\frac{d_i'+e_j'}{n}-\frac{w}{n^2},\qquad
 \sum H_{ij}^2=\frac{L}{n}-\frac{w^2}{n^2}.
\end{equation}
Then $z+H$ has the required margins and entries within $3\epsilon$ of $z$. We check that the typical table $Z$ also lies in a fixed compact interval. Order its rows by $\alpha_i$ in \eqref{eq:logits}. The largest and smallest rows bound each column average, which lies in $[z-\epsilon,z+\epsilon]$. Their row totals differ by at most $2n\epsilon$, so their gap in some column is at most $2\epsilon$. In this column both entries are within $3\epsilon$ of $z$. Hence the range of $\alpha_i$ is $O(\epsilon)$ by the derivative of $\log q$. This bounds the range of $\log q(Z_{ij})$ in every column. Since the column averages remain near $z$, choosing $\epsilon$ small keeps these logarithms in a compact subinterval of $(-\infty,0)$, as required.

For $f_z(u)=g(z)+g'(z)(u-z)-g(u)$ we have $f_z(u)\asymp(u-z)^2$ on the enlarged compact interval, since $-g''(u)=1/v(u)$. Optimality and equality of totals imply
\[
 \sum (Z_{ij}-z)^2\le K\sum f_z(Z_{ij})
 \le K\sum f_z(z+H_{ij})\le K' L/n .
\]
The likelihood ratio on the fiber is constant, giving
$p_z(r,c)=\exp(-\sum f_z(Z_{ij}))p_Z(r,c)$.
It remains to compare determinants. For a column $a_{ij}$ of $A$,
\[
 a_{ij}^\top V_z^{-1}a_{ij}=\frac{d}{n^2 v(z)}.
\]
Indeed the orthogonal projector onto the row space of $A$ has equal diagonal entries by row and column permutations of the table, and trace $d$. Deleting the redundant sum leaves the same space. By concavity of log determinant,
\[
 \log\frac{\det V_Z}{\det V_z}
 \le\operatorname{tr}\big(V_z^{-1}(V_Z-V_z)\big)
 \le\frac{K}{n}\sum|Z_{ij}-z|\le K'\sqrt{L/n}.
\]
Now apply \eqref{eq:bh} at $Z$ and absorb the square root into $K(1+L/n)$.
\end{proof}

\begin{lemma}[A Shift of the Margins]\label{lem:shift}
In the setting of Lemma~\ref{lem:completion} suppose $nz$ is an integer. Let two compatible integer margin pairs differ by $(d',e')$, and let $L=\|d'\|_2^2+\|e'\|_2^2$. Their probabilities under the constant mean $z$ differ in absolute value by at most
\begin{equation}\label{eq:shift}
 K\Gm(z)\big((\log n)^3\sqrt{L/n}+n^{-2}\big).
\end{equation}
The estimate is uniform in the locations of the two pairs.
\end{lemma}
\begin{proof}
The claim is immediate for $L=0$. Fourier inversion bounds the difference by the integral of $|F_z|\,|1-e^{\mathrm i\beta}|$ with $\beta=\sum_i d_i's_i+\sum_j e_j't_j$. This inversion remains valid for infeasible compatible targets. On the box of \eqref{eq:tail}, Taylor expansion gives
\[
 |F_z|\le \exp\{-\theta^\top V_z\theta/2+K(\log n)^4\},
\]
since $n^2$ quartic remainders are each $O((\log n)^4/n^2)$. Under the centered Gaussian of covariance $V_z^{-1}$, $\Var(\beta)\le L/(nv(z))$. In fact, writing $\Delta$ for the shift with its last column coordinate dropped, we have $AH=\Delta$ by \eqref{eq:lift}. Therefore
\[
 \Delta^\top V_z^{-1}\Delta
 = v(z)^{-1}\|A^\top(AA^\top)^{-1}AH\|_2^2
 \le v(z)^{-1}\|H\|_2^2 ,
\]
where matrices in this expression are vectorized. On $|\beta|>(\log n)^3\sqrt{L/(nv(z))}$ in the box the integral is at most
$4\Gm(z)\exp(K(\log n)^4-(\log n)^6/2)$.
On the rest use $|1-e^{\mathrm i\beta}|\le|\beta|$ and the absolute integral in \eqref{eq:bh}. Equation~\eqref{eq:tail} handles the complement of the box.
\end{proof}

\section{The Two Side Sums and the Singleton Law}\label{sec:one}
\subsection{Removing the Corner}
For this section and Section~\ref{sec:fixed}, $h$ is fixed. Use $z_0=D/n$ and $q_0=q(z_0)$. Given $Y$, set $t_i=R-r_i(Y)$ and $u_j=R-c_j(Y)$. A negative side sum gives zero weight. For any nonnegative integer vectors $t,u$ with equal totals, choose independent uniform weak compositions of each $t_i$ and $u_j$ into $n$ parts. A weak composition is an ordered list of nonnegative integers with the specified sum. Let $B$ be the sum of the $h$ composition vectors for $t$, and $E$ the sum for $u$. Define
\begin{align}
 A_n(t,u)&=\E\,p_{z_0}(D\one-E,D\one-B),\label{eq:average}\\
 f_n(l)&=\binom{n+l-1}{n-1}q_0^{l/2},\qquad H_n(l)=f_n(l)^2.\nonumber
\end{align}
Then the number of tables with corner $Y$ is exactly
\begin{equation}\label{eq:weight}
 (1-q_0)^{-n^2}q_0^{-nD}\, A_n(t,u)
     \prod_i f_n(t_i)\prod_j f_n(u_j).
\end{equation}
Indeed every compatible bulk has total $nD-\sum t_i$, hence geometric mass $(1-q_0)^{n^2}q_0^{nD-\sum t_i}$. Inverting this mass and counting both sets of compositions proves the identity. The function $A_n$ makes sense even at margin pairs for which no given corner is possible.

When $h=1$, normalizing $H_n$ alone over all $l\ge0$ gives the law of two independent negative-binomial totals with parameters $n,\sqrt{q_0}$ conditioned to agree, in the convention of \cite[(2)]{DeS}. The table imposes two further factors, the cutoff $l\le R$ and the weight $A_n(l,l)$.

\begin{lemma}[Stability of the Averaged Completion Factor]\label{lem:stability}
Fix $h\ge1$, $K_0>0$ and $M\ge0$. For all sufficiently large $n$, uniformly over compatible pairs $t,u\in\{0,\ldots,\lfloor K_0 n\rfloor\}^h$,
\[
 c\,\Gm(z_0)\le A_n(t,u)\le K\Gm(z_0).
\]
If $(t',u')$ is another such pair with $\max(\|t-t'\|_\infty,\|u-u'\|_\infty)\le M\sqrt n$, then
\begin{equation}\label{eq:stab}
 \left|\frac{A_n(t,u)}{A_n(t',u')}-1\right|
 \le K' n^{-1/4}(\log n)^3 .
\end{equation}
Constants may depend on $h,K_0,M,C$. The totals of $t$ and $t'$ may differ.
\end{lemma}
\begin{proof}
For a uniform weak composition $V$ of $l$ into $n$ parts,
\begin{equation}\label{eq:composition}
 \E V_i=l/n,\qquad \E\sum_i V_i^2=l+\frac{2l(l-1)}{n+1}.
\end{equation}
For the factorial second moment of the first part, take the coefficient of $w^l$ in $2w^2(1-w)^{-n-2}$ and divide by $\binom{n+l-1}{n-1}$. The formula includes $l=0,1$.

\smallskip\noindent\textit{A lower bound before division.}
Write $\Gamma=\Gm(z_0)$ and $P=p_{z_0}(D\one-E,D\one-B)$ for the random completion probability. Each of $B,E$ is the sum of $h$ composition vectors. By Cauchy--Schwarz in the $h$ summands and \eqref{eq:composition},
\[
 L_0=\|B\|_2^2+\|E\|_2^2,\qquad
 \E L_0\le J_0n,\qquad J_0=1+2h^2(K_0+2K_0^2).
\]
On $L_0\le2J_0n$ the maximum absolute deviation is at most $\sqrt{2J_0n}$, hence at most $\epsilon n$ for large $n$. The two residual totals agree because $\sum t_i=\sum u_j$. Lemma~\ref{lem:completion} gives $P\ge c_0\Gamma$ on this event, where $c_0=\exp(-K(1+2J_0))$. Since the event has probability at least $1/2$, $\E P\ge c_0\Gamma/2$. The upper bound $P\le K\Gamma$ holds everywhere, including infeasible realizations.

\smallskip\noindent\textit{Coupling the side vectors.}
Use one independent P\'olya urn per line, initially with one ball of each of $n$ colors. Return each draw and add one ball of its color. An ordered sequence of length $l$ with counts $v_i$ has probability $\prod_i v_i!/[n(n+1)\cdots(n+l-1)]$. Multiplication by $l!/\prod_i v_i!$ makes the probability constant on compositions. The ordered draws are exchangeable. In particular, two distinct draws agree with probability $2/(n+1)$, as seen from the first two draws. In any block of length $d$, the sum of squared counts is the number of ordered pairs of equal colors, including the $d$ diagonal pairs. Its expectation is therefore $d+2d(d-1)/(n+1)$, a second derivation of \eqref{eq:composition}.

Thus for readings at two lengths on the same urn, the difference of the count vectors, up to an overall sign, is uniform on compositions of the length difference. This uses unconditional exchangeability. It makes no independence assertion between the increment and the early counts.

Let $P'$ denote the probability at the other reading. In the shift of the two bulk margins the squared length is
\[
 L_\Delta=\|B-B'\|_2^2+\|E-E'\|_2^2.
\]
For a single length difference $d\le M\sqrt n$, \eqref{eq:composition} is at most $M\sqrt n+2M^2$. Hence $\E L_\Delta\le J_1\sqrt n$ with $J_1=2h^2(M+2M^2)$. The estimate is unchanged if some lengths increase while others decrease.

\smallskip\noindent\textit{Averaging the Fourier estimate.}
Since $nz_0=D$ is integral, Lemma~\ref{lem:shift} applies to every coupled outcome. Cauchy--Schwarz gives $\E\sqrt{L_\Delta}\le\sqrt{\E L_\Delta}$. Consequently
\begin{align*}
 |\E P-\E P'| &\le \E |P-P'|
 \le K\Gamma\left(\frac{(\log n)^3}{\sqrt n}\sqrt{\E L_\Delta}+n^{-2}\right),\\
 \left|\frac{\E P}{\E P'}-1\right|
 &\le \frac{2K}{c_0}\left((\log n)^3\sqrt{J_1}\, n^{-1/4}+n^{-2}\right).
\end{align*}
This proves \eqref{eq:stab}. In particular, no pointwise relative estimate on a rare completion was used.
\end{proof}

\subsection{The Discrete Saddle Point}
Write $l_0=\lfloor an\rfloor$ and fix $K_0>\max(a,b)+1$. We record the estimates that will justify summation through the cutoff. Direct division gives
\begin{equation}\label{eq:ratio}
 F_n(l)=\log\frac{H_n(l+1)}{H_n(l)}
 =\log q_0+2\log\frac{n+l}{1+l},\qquad
 F_n'(l)=\frac{-2(n-1)}{(n+l)(1+l)}
\end{equation}
using the real extension of the expression on the right. Since $q_0=q(C)+O(n^{-1})$, $F_n(l_0)=O(n^{-1})$. On $0\le l\le K_0 n$ we have $F_n'(l)\le-c/n$. On $|l-an|\le M\sqrt n$ it is $-2/(nv(a))+O_M(n^{-3/2})$. Summing the log ratios forward or backward yields
\begin{align}
 \frac{H_n(l)}{H_n(l_0)}
 &\le K\exp(-c'(l-an)^2/n) &&(0\le l\le K_0 n),\label{eq:envelope}\\
 \log\frac{H_n(l)}{H_n(l_0)}
 &=-\frac{(l-an)^2}{nv(a)}+o(1) &&(|l-an|\le M\sqrt n),\label{eq:normal}
\end{align}
uniformly on the indicated sets. The $O(n^{-1})$ value at $l_0$ contributes only $O(|l-l_0|/n)$.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
By \eqref{eq:weight} the mass at $S=l$ is proportional to $H_n(l)A_n(l,l)$ for $0\le l\le R$. Divide by the positive reference weight $H_n(l_0)A_n(l_0,l_0)$, even when $l_0>R$. In cases (ii) and (iii), Lemma~\ref{lem:stability} and \eqref{eq:normal} give the ratio $\exp(-w^2/v(a))+o(1)$ on compact sets of $w=(l-an)/\sqrt n$ before the cutoff. The bound \eqref{eq:envelope} times a constant is integrable on the scaled grid even with any fixed power of $|w|$. Thus the normalizing sum divided by $\sqrt n$ tends, in these units, to
\[
 \int_{-\infty}^{s_*}e^{-w^2/v(a)}\,dw,
 \qquad s_*=s\ \text{in (ii)},\quad s_*=+\infty\ \text{in (iii)}.
\]
The upper endpoint follows from $l\le R$. This proves the asserted limits and moment convergence by reflection. It also gives a local limit. Uniformly for admissible $w$ in compact sets, $\sqrt n\,\Prob(S=l)$ equals the integrand divided by this integral up to uniform $o(1)$.

In case (i), at $X_{11}=k$ compare with $k=0$. For fixed $k$ the ratio of the $H_n$ factors tends to $\rho^k$ with $\rho=q(b)^2/q(C)<1$. Since $F_n$ decreases, for any $\rho'\in(\rho,1)$ the ratio is at most $(\rho')^k$ for all $0\le k\le R$ and large $n$. The $A_n$ ratio is uniformly bounded and tends to one for fixed $k$. Summing gives the geometric law, in total variation and with moments.

Finally suppose (iv) holds. Set $\lambda_n=F_n(R-1)$. Equation~\eqref{eq:ratio} gives $\lambda_n\sim |m|/(n\sigma^2)$, so $\lambda_n\to0$ from above, and $1/\lambda_n=o(\sqrt n)$. For $k=O(1/\lambda_n)$,
\[
 \log\frac{H_n(R-k)}{H_n(R)}=-k\lambda_n+O(k^2/n)=-k\lambda_n+o(1).
\]
For all feasible $k$ the ratio is at most $e^{-k\lambda_n}$. Lemma~\ref{lem:stability} and Riemann sums with mesh $\lambda_n$ now give the exponential limit with all moments.
\end{proof}

\section{A Fixed Number of Exceptional Lines}\label{sec:fixed}
\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For (i), use the weight \eqref{eq:weight} relative to $Y=0$. Each side contributes the square root of the singleton $H_n$ ratio, at a displacement equal to a row or column sum of $Y$. The total displacement is $2\sum_{ij}Y_{ij}$. Below the threshold this gives $\rho^{\sum Y_{ij}}$ in the limit, with a summable bound $K(\rho')^{\sum Y_{ij}}$ using the notation of the preceding proof. In the approaching regime of Theorem~\ref{thm:one}(iv) the corresponding bound is $K\exp(-\lambda_n\sum Y_{ij})$. On bounded sets in the scaled variables $\lambda_n Y_{ij}$, the $A_n$ ratio tends uniformly to one and the $H_n$ calculation gives the same exponential up to a factor $1+o(1)$. Every bounded nonnegative scaled box is feasible for large $n$ since $1/\lambda_n=o(\sqrt n)$ and Lemma~\ref{lem:stability} applies. Product sums give the claims.

For (ii) use reference vectors $t=u=l_0\one$ and the corresponding product of weights in \eqref{eq:weight}. On compact subsets of the nonnegative orthant in the coordinates $W=Y/\sqrt n$, the ratio tends uniformly to \eqref{eq:density} by \eqref{eq:normal} and Lemma~\ref{lem:stability}. The cutoff on each row and column is then automatic. Since $m/\sqrt n$ is bounded, \eqref{eq:envelope} gives an upper bound of the form $K\exp(-c\sum W_{ij}^2)$, using nonnegativity and $\sum_i r_i(W)^2\ge\sum W_{ij}^2$. Riemann summation with mesh $1/\sqrt n$ proves (ii), including the moment assertion.

For (iii) keep the same reference weight but change lattice coordinates. Specify $t_1,\ldots,t_h$, $u_1,\ldots,u_{h-1}$ and $Y_{ij}$ with $i,j<h$. The final $u_h$ is determined by the common total. The final column and row of $Y$ are then uniquely recovered by subtraction. All recovered values are integral, and it suffices to test nonnegativity of the corner and the side sums. The associated scaled free coordinates are
\begin{equation}\label{eq:coords}
 \ell_i=\frac{t_i-an}{\sqrt n},\quad
 d_j'=\frac{u_j-an}{\sqrt n},\quad
 W_{ij}=\frac{Y_{ij}}m\quad (i,j<h\ \text{for the free entries}).
\end{equation}
Here $\ell$ has $h$ free coordinates and $d'$ has $h-1$. The remaining coordinate satisfies $d'_h=\sum_i\ell_i-\sum_{j<h}d_j'$. In the full scaled corner the row sums are $1-\ell_i\sqrt n/m$ and column sums $1-d_j'\sqrt n/m$.

For example, the recovered bottom right entry is
\[
 Y_{hh}=R-t_h-\sum_{j<h}(R-u_j)+\sum_{i,j<h}Y_{ij}.
\]
There is no divisibility constraint. On bounded sets the constraints therefore tend to those of $\Birk_h$, except on the boundary of the limiting polytope in its free coordinates. That boundary lies in finitely many proper hyperplanes. For example, the all-$1/h$ matrix is strictly interior. Outside strips of width $\varepsilon$ about these hyperplanes, membership stabilizes uniformly on each compact box. A strip in that box has rescaled lattice mass $O(\varepsilon+1/m)$, by summing first along a free corner coordinate with nonzero coefficient. Thus its contribution vanishes as $n\to\infty$ followed by $\varepsilon\downarrow0$. The rescaled product of mesh widths is $n^{-(2h-1)/2}m^{-(h-1)^2}$. Multiplying sums by this factor and using \eqref{eq:normal} gives the limiting weight
\[
 \one_{\{W\in\Birk_h\}}\exp\left(-\frac{\|\ell\|_2^2+\|d'\|_2^2}{2v(a)}\right)
\]
in the free coordinates, by Lemma~\ref{lem:stability}. Both affine coordinate maps have constant volume factors which disappear on normalization.

To remove compact cutoffs, put $J=\|(\ell,d')\|_2$. Every admissible corner entry is bounded after scaling by $1+J\sqrt n/m\le1+J$ eventually. At given side sums the number of choices of free corner entries divided by $m^{(h-1)^2}$ is at most $(2+J)^{(h-1)^2}$. Equations~\eqref{eq:envelope} and \eqref{eq:average} with Lemma~\ref{lem:stability} bound the remaining weight ratio by $K e^{-cJ^2}$. This controls every polynomial moment uniformly on the scaled grids. The limit has positive finite mass and factors into the two asserted laws.
\end{proof}

For the line variance, the unit normal to $\mathcal H$ is $(\one,-\one)/\sqrt{2h}$. Subtracting its rank-one projector from the identity gives diagonal $1-1/(2h)$. The use of mixed moments in Theorem~\ref{thm:fixed} justifies passing to variances.

\section{The Cost of the Exceptional Margins}\label{sec:cost}
Here $1\le h=o(n)$ is arbitrary. The bounds will be uniform in $h$. By uniqueness, symmetry and \eqref{eq:logits} the typical table consists of three constant means satisfying \eqref{eq:block}. Conversely the last equation gives additive log parameters, so a positive solution is unique.

\begin{lemma}[Scales of the Three Means]\label{lem:means}
We have $z\to C$, $y\to\min(b,a)$ and $\inf x>0$ for large $n$. If $b<a$ then $x\to x_b$, if $b>a$ then $x\sim(b-a)n/h$, and if $b=a$ then $x\to\infty$ with \eqref{eq:cross} whenever $m/\sqrt{nh}\to s\in\R$.
\end{lemma}
\begin{proof}
Since $y\le R/n$ we have $z=C+O(h/n)$. A subsequence with $y\to0$ forces $x\to0$ by \eqref{eq:block}, contradicting $R/n\to b>0$. Thus $x$ stays bounded below too. Every limit of $y$ is at most $a$ since $q(x)\le1$. If $x$ stays bounded along a convergent subsequence then $y\to b<a$ and the limit of $x$ is $x_b$. Along any subsequence with $x\to\infty$ we have $y\to a$ and $hx/n\to b-a$. These possibilities give all the stated limits outside the window.

When $b=a$, put $a_z=z+\sqrt{z(1+z)}$ and $\eta=h/n$. Since $q(a_z)^2=q(z)$,
\[
 \log q(a_z)-\log q(y)=\tfrac12\log(1+1/x).
\]
Using $(\log q)'=1/v$ gives $a_z-y=(\sigma^2+o(1))/x$. Thus
\[
 \frac{m}{n}=\eta x-\frac{\sigma^2+o(1)}{x}+O(\eta).
\]
Divide by $\sqrt\eta$ and solve the quadratic for the positive root in $x\sqrt\eta$. This gives \eqref{eq:cross}.
\end{proof}

\subsection{The Probability of Balanced Corner Margins}
Let $S_l$ denote the sum of $l$ independent $\Geom(u)$ variables, with the mean shown by a subscript on probabilities. For integers $p\ge0$,
\begin{equation}\label{eq:nb}
 \Prob_u(S_l=p)=\binom{l+p-1}{p}(1-q(u))^l q(u)^p .
\end{equation}
Uniformly for $u$ in a compact subinterval of $(0,\infty)$,
\begin{equation}\label{eq:nbest}
 \sup_p\Prob_u(S_n=p)\le K n^{-1/2},\qquad
 \inf_{|p-nu|\le 2\sqrt n}\Prob_u(S_n=p)\ge c n^{-1/2}.
\end{equation}
Indeed, the successive probability ratio is $q(u)(n+p)/(p+1)$, so the mode is within $O(1)$ of $nu$. At $u'=p/n>0$, Stirling's inequalities in \eqref{eq:nb} give probability comparable to $(n u'(1+u'))^{-1/2}$ with absolute constants when $p,n\ge1$. The ratio of the probability under $u$ to that under $u'$ is $\exp(-n f_u(u'))$ with $f$ as in Lemma~\ref{lem:completion}. On the indicated window this ratio is bounded away from zero.

\begin{lemma}[Balanced Corner]\label{lem:balanced}
Put $p=\lfloor hx\rfloor$, $d_h=2h-1$. Under $Q$ the probability that all $h$ row and $h$ column sums of $Y$ are $p$ is at least
\[
 \exp(-K h\log(h+1))(1+x)^{-d_h}.
\]
\end{lemma}
\begin{proof}
The probability of total $hp$ is at least $c/[h(1+x)]$. To see this use \eqref{eq:nb} with $l=h^2$ and the tilted mean $x'=p/h$. When $x'\ge x/2$, $h^2 f_x(x')\le K$ since $|x-x'|\le1/h$ and $x$ stays bounded below. The Stirling bound at $x'$ proves the claim. If $x'<x/2$, then $hx<2$, so $h$ and $x$ stay bounded and \eqref{eq:nb} gives a uniform positive bound, also for $p=0$.

Conditional on this total all arrays are equally likely. Among all pairs of margins with this total, the balanced pair maximizes the count. To balance two columns while keeping the row sums fixed, expose the other columns. For residual row totals $w_i$ the counts for the first of the two column totals are the coefficients of
$\prod_i(1+u+\cdots+u^{w_i})$. These are symmetric unimodal. Indeed a nonnegative symmetric unimodal sequence is a nonnegative sum of centered interval indicators, and the convolution of two interval indicators is a symmetric trapezoid, possibly triangular. Moving one unit from a larger column to a smaller one when their gap is at least two can only increase the count. Iterate, then balance rows by the same argument. There are at most $(1+hp)^{2h-2}$ pairs of margins since the last sum on each axis is forced. Consequently the balanced probability is at least
\[
 \frac{c}{h(1+x)}(1+hp)^{-2h+2}
 \ge c\,h^{-4h+3}(1+x)^{-2h+1},
\]
where $1+hp\le h^2(1+x)$. This includes $h=1$.
\end{proof}

\subsection{A Matched Upper and Lower Bound}
Let $\mathcal E$ be the event of all prescribed margins under $Q$, let $\mathcal F$ be the corner together with the two sides and put $J=\{1,\ldots,h-1\}^2$. For this subsection abbreviate
\[
 s_n=n^{-1/2},\qquad r_x=(1+x)^{-1},\qquad d_h=2h-1,\qquad
 L_*=\min\{1,r_x/s_n\}.
\]
There are two useful forms of the same scale,
\begin{equation}\label{eq:costscale}
 B_*=\Gm(z)n^{-h}L_*^{d_h}
 =\Gm(z)s_n\min(s_n,r_x)^{d_h}.
\end{equation}
The equality follows from $d_h+1=2h$. A loss of a power of $n$ here could invalidate the argument for a slowly growing corner.

\begin{lemma}[Conditioning Cost]\label{lem:cost}
Let $R/n\to b>0$, $D=Cn+O(1)$, $C>0$, and $1\le h=o(n)$. There is a constant $K$ depending only on $b,C$ such that, for all sufficiently large $n$,
\begin{align}
 Q(\mathcal E)&\ge e^{-K h\log(h+1)}B_* ,\label{eq:costlower}\\
 \sup_w Q(\mathcal E\mid X_J=w)&\le e^{K h}B_* ,\label{eq:costupper}\\
 \sup_w Q(\mathcal E\mid X_{\mathcal F}=w)&\le K\Gm(z).\label{eq:costfringe}
\end{align}
The suprema are over nonnegative integer arrays. When $h=1$, $J$ is empty.
\end{lemma}
\begin{proof}
Write $\Gamma=\Gm(z)$. Conditional on a specified corner and both sides, the bulk is still product geometric under $Q$. If the exceptional margins fail or the bulk residuals are infeasible, the conditional probability is zero. Otherwise \eqref{eq:sup} on the ordinary square gives \eqref{eq:costfringe}. In particular no integrality of $nz$ is required.

\smallskip\noindent\textit{The free positions.}
Given $X_J=w$, write $a_i$ for the missing entry at the end of row $i<h$, $b_j$ for the missing entry at the bottom of column $j<h$, and $c$ for the bottom right corner entry. If $\alpha,\beta$ are the resulting corner margins, then
\begin{equation}\label{eq:recover}
 a_i=\alpha_i-\sum_{j<h}w_{ij},\quad
 b_j=\beta_j-\sum_{i<h}w_{ij},\quad
 c=\alpha_h-\sum_{j<h}b_j .
\end{equation}
Thus all $h$ row totals and just the first $h-1$ column totals determine these $d_h$ entries. The omitted column total is fixed by compatibility. In the singleton case the only unknown is $c$. For $h=4$, Figure~\ref{fig:recover} shows the seven free positions and the order of recovery.
\begin{illustration}{fig:recover}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.94cm,y=-.75cm]
\fill[ink!5] (0,0) rectangle (3,3);
\fill[teal!16] (0,3) rectangle (3,4) (3,0) rectangle (4,3);
\fill[amber!22] (3,3) rectangle (4,4);
\foreach \i in {0,...,4}{\draw[steel,thin] (\i,0)--(\i,4) (0,\i)--(4,\i);}
\foreach \i in {1,2,3}{
 \node[teal] at (3.5,\i-.5) {$a_{\i}$};
 \node[teal] at (\i-.5,3.5) {$b_{\i}$};
 \node[ink] at (4.44,\i-.5) {$\alpha_{\i}$};
 \node[ink] at (\i-.5,4.51) {$\beta_{\i}$};}
\node[ink] at (4.44,3.5) {$\alpha_4$};
\node[steel] at (3.5,4.51) {$\beta_4$};
\node[amber] at (3.5,3.5) {$c$};
\node[ink,fill=ink!5,inner sep=2pt] at (1.5,1.5) {fixed $w$};
\end{scope}
\begin{scope}[shift={(5.35,-.16)},y=-1cm]
\node[head,anchor=west] at (0,0) {Recovering the missing entries};
\node[anchor=west] at (0,.81) {1.\quad Rows $1,2,3$ give $a_1,a_2,a_3$.};
\node[anchor=west] at (0,1.56) {2.\quad Columns $1,2,3$ give $b_1,b_2,b_3$.};
\node[anchor=west] at (0,2.31) {3.\quad Row $4$ gives $c=\alpha_4-b_1-b_2-b_3$.};
\node[anchor=west] at (0,3.2) {Then $\beta_4=a_1+a_2+a_3+c$ is forced.};
\end{scope}
\end{tikzpicture}
\figtext{The fixed interior and the $2h-1$ free entries at $h=4$. With the interior fixed, each admissible list of four row totals and three column totals has a unique completion. The last column sum is redundant for recovery, but matching the corresponding side sum still costs one probability factor.}
\end{illustration}

\smallskip\noindent\textit{Lower bound for the corner.}
Set $p=\lfloor hx\rfloor$ and let $M_p$ be the probability of corners with every line sum $p$. For each such array add any of $0,\ldots,l-1$ independently at every free position, with
\[
 l=1+\left\lfloor\frac{\min\{1+x,\sqrt n\}}h\right\rfloor .
\]
This gives $l^{d_h}$ distinct outputs per array and disjoint sets of outputs across arrays. Indeed the inner square is unchanged. The output margins minus $p$ determine the added entries by \eqref{eq:recover} with zero interior. Subtracting the increments recovers the starting array.

If the total increment is $j$, the ratio of the output and input masses is $q(x)^j$. Uniformly over these choices,
\[
 q(x)^j\ge q(x)^{d_h(l-1)}\ge \exp(-2(1+x)/x)\ge c_1>0,
\]
since $\log(1+1/x)\le1/x$, $d_h\le 2h$, and $x$ stays bounded below by Lemma~\ref{lem:means}. Every new line sum differs from $hx$ by at most $1+h(l-1)\le1+\sqrt n$. The mass of the enlarged set of corners is therefore at least
\begin{equation}\label{eq:manycorners}
 c_1 l^{d_h}M_p
 \ge c_1 e^{-K h\log(h+1)}(l r_x)^{d_h}.
\end{equation}
Here the last inequality is Lemma~\ref{lem:balanced}.

\smallskip\noindent\textit{Completing these corners.}
For each such corner every required side sum differs from $ny=R-hx$ by at most $2\sqrt n$. All are positive for large $n$ because $y$ stays bounded below. The sides meet them with probability at least $(c_2s_n)^{2h}$ by \eqref{eq:nbest}. Given these sums the $2h$ side vectors are independent uniform compositions. The sums in the two rectangles have the same total $hR-\sum Y_{ij}$.

In each ordinary line the residual sum has bias at most $2h/\sqrt n$ relative to $nz=D-hy$. This follows by dividing each prescribed side sum by $n$. Its variance is at most $K_0h$ by \eqref{eq:composition} and independence across exceptional lines. Dependence between different ordinary lines is harmless. If $L$ is the sum of squares of the $2n$ residual deviations, then
\[
 \E L\le 2n(K_0h+4h^2/n)\le K_1nh .
\]
On $L\le2K_1nh$, which has conditional probability at least $1/2$, every deviation is at most $\sqrt{2K_1nh}=o(n)$. The bulk lower bound \eqref{eq:lower} applies there. The average conditional bulk probability is at least $\Gamma e^{-K_2h}$, after absorbing the factor $1/2$.

Combining the factors, and using $l s_n r_x\ge \min(s_n,r_x)/h$, gives
\begin{align*}
 Q(\mathcal E)
 &\ge c_1 e^{-K h\log(h+1)}(l r_x)^{d_h}(c_2s_n)^{d_h+1}\Gamma e^{-K_2h}\\
 &\ge c_1 c_2^{2h}h^{-d_h}e^{-K h\log(h+1)-K_2h}B_* .
\end{align*}
As $d_h\le2h$ and $\log(h+1)\ge\log 2$, this implies \eqref{eq:costlower} even when $l=1$.

\smallskip\noindent\textit{Upper bound for a fixed interior.}
Given $X_J=w$ the free entries are independent geometric variables. We can restrict to the finite set of configurations with all corner line sums at most $R$. An empty set gives probability zero. Write $p_u$ for the probability that a side line sums to $u$, setting it equal to zero for negative integers, and put $U=K_3s_n$ with $K_3\ge1$ from \eqref{eq:nbest}. Every completed corner has side success probability at most $U^{d_h+1}$. Summing against the corner probabilities preserves this bound.

Alternatively, every free configuration has mass at most $r_x^{d_h}$. The map to the required side sums $(R-\alpha_i)_{i\le h},(R-\beta_j)_{j<h}$ is injective by \eqref{eq:recover}. The sum of the products of the $d_h$ corresponding probabilities $p_u$ over the image is at most the sum over all vectors, namely one. The last column side probability is at most $U$. Thus the probability of the exceptional margins is at most
\[
 \min\{U^{d_h+1},\, U r_x^{d_h}\}
 \le K_3^{d_h+1}s_n\min(s_n,r_x)^{d_h}.
\]
Applying \eqref{eq:costfringe} and \eqref{eq:costscale} proves \eqref{eq:costupper}.
\end{proof}

\section{Local Laws for Growing Corners}\label{sec:many}
\subsection{Distributing the Conditioning Cost}
Write $\KL(P\|Q)=\E_P\log(dP/dQ)$ for relative entropy. Conditioning a product law on $\mathcal E$ gives density $Q(\mathcal E\mid X_A)/Q(\mathcal E)$ on any set of cells $A$. Since $P=Q(\,\cdot\mid\mathcal E)$, Lemma~\ref{lem:cost} yields
\begin{align}
 \KL(P_J\|Q_J)&\le K h\log(h+1),\label{eq:kj}\\
 \KL(P_{\mathcal F}\|Q_{\mathcal F})&\le K h\log n,\qquad
 \KL(P\|Q)\le K n\log n.\label{eq:kf}
\end{align}
Indeed $x\le R/h=O(n)$, so $\log(1/L_*)=O(\log n)$. Hadamard's inequality gives $\det V_z\le(nv(z))^{2n-1}$, which bounds $-\log\Gm(z)$ by $O(n\log n)$. The last divergence equals $-\log Q(\mathcal E)$.

\begin{lemma}[Entropy of Selected Coordinates]\label{lem:entropy}
Suppose a group of coordinate permutations preserves the joint law of $(X_A,X_B)$, preserving the two disjoint sets and acting transitively on $B$. Suppose $Q_B$ is an invariant product law, and all variables under $P$ have finite support with positive reference masses there. For $I\subset B$ and $A'\subset A$,
\[
 \E_P\KL(P_{I\mid A'}\|Q_I)
 \le\frac{|I|}{|B|}\E_P\KL(P_{B\mid A}\|Q_B).
\]
The conditional laws are evaluated at the observed values of the conditioning variables.
\end{lemma}
\begin{proof}
By convexity, enlarging $A'$ to $A$ only increases the expected divergence on the left. Fix an order on $B$. Use the chain rule on each translate of $I$ conditioning first on $A$. In each summand, conditioning additionally on all earlier coordinates of $B$ can only increase its expected divergence from the one-coordinate reference. In detail, write $B_{<j}$ for the predecessors of $j$ and set
\[
 D_j=\E_P\KL(P_{j\mid A,B_{<j}}\|Q_j).
\]
For every group element $\pi$ the expected divergence on $\pi I$ given $A$ is at most $\sum_{j\in\pi I} D_j$. The left side is invariant because the joint law is invariant and $\pi A=A$ as a set. This uses the expectation over $X_A$. It requires no symmetry for a particular observed value. Averaging over the finite permutation group gives $|I|\sum_{j\in B} D_j/|B|$, as required by the chain rule.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:many}]
If $k_c\ge h$ the stated bound is trivial after increasing $K$. Otherwise at least one exceptional row and one exceptional column avoid the selected corner cells. Relabel to put these cells inside $J$. Under permutations of its $h-1$ rows and columns $P_J$ is invariant. By Lemma~\ref{lem:entropy} with empty $A$ and \eqref{eq:kj}, the divergence for those cells is bounded by
\[
 \frac{k_c}{(h-1)^2}K h\log(h+1)\le K'\frac{k_c\log(h+1)}{h}.
\]
For all other selected cells use the order corner, upper side, left side, bulk. Each entire block is transitive under permutations preserving all preceding blocks as sets. For a side with $k$ selected entries the expected divergence conditional on the earlier selected entries is at most
$k/(hn)$ times the conditional divergence for that side given all preceding blocks. By the chain rule this latter expected divergence is at most $\KL(P_{\mathcal F}\|Q_{\mathcal F})$. For $k$ bulk entries the factor is $k/n^2$ and the cost is at most $\KL(P\|Q)$. Summing the chain rule for the selection and using \eqref{eq:kf} proves \eqref{eq:TV} by Pinsker's inequality.

The limits now follow from Lemma~\ref{lem:means}. In particular, for $u\to\infty$ a geometric variable $Z_u$ of mean $u$ satisfies $\Prob(Z_u/u>t)=q(u)^{\lfloor ut\rfloor+1}\to e^{-t}$ for $t\ge0$. For finite positive limiting means the mass functions converge in total variation. Products give the joint statements.
\end{proof}

The same argument for the two sides and the bulk applies to \emph{every} $1\le h=o(n)$ with the entire true corner retained. For any $k$ selected cells $I$ outside the corner it gives
\begin{equation}\label{eq:retain}
 \TV\big(\Law_P(Y,X_I),\,\Law_P(Y)\otimes Q_I\big)
 \le K\sqrt{k\log n/n}.
\end{equation}
Indeed the initial corner divergence is then zero. In particular it supplies the side and bulk limits jointly with Theorems~\ref{thm:one} and~\ref{thm:fixed}. It makes no independence assertion between $Y$ and the full side sums.

\subsection{Why a Single Cell Cannot Concentrate}\label{sec:switch}
A direct switching argument rules out the proposed Gaussian law in a thin corner without any asymptotic enumeration. Suppose $h\ge2$ and $A_n^*\to\infty$ is a deterministic scale. If $X_{11}/A_n^*\to1$ in probability, symmetry forces all four cells of the first $2\times2$ square into $[(1-\epsilon)A_n^*,(1+\epsilon)A_n^*]$ with probability tending to one. Given the exterior, completions are uniform over feasible integer shifts by
\[
 k\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
If any completion lies in the four intervals, it permits at least $2\lfloor(1-\epsilon)A_n^*\rfloor+1$ shifts. At most $2\epsilon A_n^*+1$ keep even the first cell in its interval. For $\epsilon=1/4$ the conditional probability is at most $1/3+o(1)$, a contradiction. Taking $A_n^*=C(B-B_c)n^{1-\delta}$ rules out the relative concentration implied by \cite[Conjecture~3.2]{DLP} in its supercritical range. These shifts preserve line sums.

\subsection{Moment Consequences}
\begin{corollary}[Mixed Moments]\label{cor:mom}
With the midpoint inequality of \cite[Theorem~1.4]{LY}, the fixed-size joint limits in Theorem~\ref{thm:many} hold with convergence of all fixed mixed moments. In particular, for $h\to\infty$, $h=o(n)$ and $b>a$,
\[
 \E X_{11}\sim(b-a)n/h,\qquad
 \Var(X_{11})\sim (b-a)^2 n^2/h^2 .
\]
For fixed $h$, the side and bulk samples in \eqref{eq:retain} admit moment convergence jointly with the normalized corner variables of Theorems~\ref{thm:one} and~\ref{thm:fixed} without the midpoint inequality.
\end{corollary}
\begin{proof}
Fix a cell and delete it. Negate the column equations and remove one redundant equation. The remaining coefficient matrix is a reduced directed bipartite incidence matrix with an edge removed, hence totally unimodular. Indeed any square minor has a column with at most one nonzero, allowing induction, or has all column sums zero. The graph stays connected for the sizes in question. At cell values $j-1,j,j+1$ the right hand sides are in arithmetic progression and the fibers are finite. The cited midpoint theorem makes the slice probabilities log-concave. The support has no holes since the feasible real projection is an interval and each integral right hand side with a nonempty bounded fiber admits an integer point by unimodularity.

For a nonnegative integer variable of this type with masses $p_j$ and tail $H(j)$, $H(j)/p_j$ is a sum of products of decreasing successive mass ratios on the support. Hence $H(j+1)/H(j)=1-p_j/H(j)$ decreases, also accounting for the constant initial tail and the final zero. Thus $H(lk)\le H(k)^l$ for positive integers $l,k$. For a tight sequence divided by scales $b_n\ge1$, choose $k=\lceil K b_n\rceil$ with $H(k)\le1/2$ uniformly. This gives a uniform exponential tail on the scaled variables. Apply this to the growing corner at its indicated scale and to unscaled side and bulk variables. H\"older's inequality gives uniform integrability of each fixed monomial.

For the last assertion fix a feasible $Y$. Relative to the product of uniform side compositions the conditional density of the sides is the bulk completion probability divided by $A_n(t,u)$. This ratio is at most a constant by Lemmas~\ref{lem:completion} and~\ref{lem:stability}. In a composition $V$ of $l\le R$, the probability of $V_i\ge k$ is the ratio of composition counts at $l-k$ and $l$, hence at most $(l/(n+l-1))^k$. This gives a uniform exponential bound. To prescribe a single bulk cell of value $j$, extract its $\Geom(z_0)$ mass and bound the remaining margin probability by Fourier inversion. Removing one factor of $F_{z_0}$ costs at most $1+2z_0$ in \eqref{eq:bh}. Averaging over the sides and dividing by $A_n(t,u)$ bounds the conditional mass by $K\Prob(\Geom(z_0)=j)$ uniformly in $Y$. Sections~\ref{sec:one}--\ref{sec:fixed} already supply all orders of moments for the normalized corner variables. Another application of H\"older proves the assertion.
\end{proof}

\subsection{Row Fluctuations and Centering}
The next estimate uses no midpoint inequality and holds on both sides of the threshold for $1\le h=o(n)$. We claim that
\begin{equation}\label{eq:rowkl}
 \E_P[(T_1-ny)^2]=O(n\log n).
\end{equation}
Let $I$ be the upper side entries of the first row, with sum $T_1$. Lemma~\ref{lem:entropy} on the entire upper side with empty conditioning set and \eqref{eq:kf} give
\[
 \KL(P_I\|Q_I)\le h^{-1}\KL(P_{\mathcal F}\|Q_{\mathcal F})=O(\log n).
\]
Take a fixed $K_0$ large enough that $|T_1-ny|\le K_0 n$ under $P$. Under $Q$, uniformly for $0\le t\le K_0n$,
\[
 Q(|T_1-ny|\ge t)\le 2e^{-c t^2/n}.
\]
Indeed, for a geometric of mean $y$ in a compact interval the centered log moment generating function is at most $K\lambda^2$ on a fixed neighborhood of zero, by Taylor expansion of $-y\lambda-\log(1+y-ye^\lambda)$. Use the exponential bound with $\lambda=\pm c' t/n$ for sufficiently small $c'>0$. Thus
$F=(c/2)\min\{(T_1-ny)^2/n,K_0^2 n\}$ satisfies $\E_Q e^F=O(1)$ by tail integration, since $Q(F>u)\le 2e^{-2u}$ for $u\ge0$. With $L=dP_I/dQ_I$, Jensen's inequality gives
\[
 \E_P F-\KL(P_I\|Q_I)=\E_P\log(e^F/L)
 \le\log\E_Q[e^F\one_{\{L>0\}}]\le\log\E_Q e^F.
\]
On the support of $P$, the truncation in $F$ is inactive. This proves \eqref{eq:rowkl}.

\begin{corollary}[Cancellation Along a Row]\label{cor:cov}
Suppose $b>a$, $h\to\infty$ and $h=o(n)$. Under the same midpoint input as in Corollary~\ref{cor:mom},
\[
 \operatorname{Cov}(X_{11},X_{12})
 \sim-\frac{\Var(X_{11})}{h-1}
 \sim-\frac{(b-a)^2n^2}{h^3}.
\]
In particular this holds for $h=\lfloor n^\delta\rfloor$ throughout $0<\delta<1$.
\end{corollary}
\begin{proof}
The row constraint and exchangeability give the exact identity
\[
 \Var(T_1)=h\Var(X_{11})+h(h-1)\operatorname{Cov}(X_{11},X_{12}).
\]
The first term is asymptotic to $(b-a)^2n^2/h$ by Corollary~\ref{cor:mom}. Theorem~\ref{thm:row}, proved in Section~\ref{sec:row} without this corollary, gives $\Var_P(T_1)\sim n v(a)$. Since $h=o(n)$ this has smaller order, proving the claim.
\end{proof}

In particular the correlation of two distinct corner cells in the same row or column is asymptotic to $-1/(h-1)$. Summing the $h(h-1)$ covariance terms cancels the leading contribution of the $h$ individual variances. This explains the difficulty with the heuristic preceding \cite[Conjecture~3.2]{DLP}. There is a separate issue with centering the side sum in \cite[Conjecture~3.1]{DLP}.

\newpage
\begin{corollary}[The Centering in Conjecture 3.1 of Dittmer, Lyu and Pak]\label{cor:center}
Take $h=\lfloor n^\delta\rfloor$, $0<\delta<1$, $R=\lfloor bn\rfloor$ and $D=\lfloor Cn\rfloor$. Put $A(u)=u+\sqrt{u(1+u)}$ and, for $b>a$, set
\[
 \chi=a A'(C)+\frac{\sigma^2}{b-a}>0.
\]
The original centerings in \cite[Conjecture~3.1]{DLP} give the following limits.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lccc@{}}
\toprule
Statistic & $\delta<1/2$ & $\delta=1/2$ & $\delta>1/2$\\
\midrule
$(T_1-bn)/\sqrt n$, $b<a$ & $0$ & $-x_b$ & $-\infty$\\
$(T_1-an)/\sqrt n$, $b>a$ & $N(0,v(a))$ & $N(-\chi,v(a))$ & $-\infty$\\
\bottomrule
\end{tabular}
\end{center}
The first row holds almost surely for any coupling across sizes. In the second row the normal limits are weak and the divergence is in probability. More precisely,
\[
 \frac{T_1-bn}{h}\longrightarrow -x_b\quad(b<a),\qquad
 \frac{T_1-an}{h}\longrightarrow -\chi\quad (b>a,\ \delta>1/2)
\]
in $L^2$. At $b=a$, $(T_1-an)/\sqrt n\to-\infty$ almost surely for every $0<\delta<1$, while $(T_1-ny)/\sqrt n\Rightarrow N(0,v(a)/3)$.
\end{corollary}
\begin{proof}
We use Theorem~\ref{thm:row}, proved independently in Section~\ref{sec:row}. Below the threshold $\mu=R-hx=bn-hx_b+o(h)$ and $d_n^2\sim h v(x_b)$. This gives the first $L^2$ limit. For almost sure convergence we also use the bounds \eqref{eq:dom1}--\eqref{eq:dom2} in that proof. For each fixed $\epsilon>0$, a displacement greater than $\epsilon h$ from $\mu$ requires a scaled displacement of at least $c_\epsilon\sqrt h$. The tail estimate \eqref{eq:envelopeJ} and \eqref{eq:grid} then give
\[
 P(|T_1-\mu|>\epsilon h)\le e^{o(h)-c_\epsilon' h}+e^{-h}.
\]
These probabilities are summable for each power $h=\lfloor n^\delta\rfloor$. Borel--Cantelli proves the first row.

Above the threshold write $\eta=h/n$. By Lemma~\ref{lem:means},
$z=C-a\eta+o(\eta)$ and $1/x\sim\eta/(b-a)$. The identity
$\log q(A(z))-\log q(y)=\tfrac12\log(1+1/x)$ and $(\log q)'=1/v$ imply
\[
 y=A(z)-(\sigma^2+o(1))/x=a-\chi\eta+o(\eta).
\]
Thus $\mu-an=-\chi h+o(h)$, while $d_n^2\sim n v(a)$. Comparing $h$ with $\sqrt n$ gives the second row and the second $L^2$ limit. In particular the shift has a fixed negative sign at $\delta=1/2$.

At $b=a$ the rounding gives $m=O(1)$. Then $x\sim\sigma\sqrt{n/h}$ by \eqref{eq:cross}, whence $\mu-an\sim-\sigma\sqrt{nh}$ and $s_x^2\sim n v(a)/2$. Combining $s_x^2$ with $s_y^2\sim n v(a)$ gives the centered normal limit. The same tail argument as below the threshold now applies to a displacement $\epsilon\sqrt{nh}$, since $d_n\asymp\sqrt n$. Thus $(T_1-an)/\sqrt{nh}\to-\sigma$ almost surely.
\end{proof}
The expansion above identifies the drift on the $h$ scale. Its $o(h)$ remainder need not be negligible on the $\sqrt n$ scale when $\delta>1/2$. The finite solution of \eqref{eq:block} supplies a centering valid for all the regimes.

\newpage
\subsection{The Size of the First-Moment Corrections}\label{sec:rates}
The mean estimate of Theorem~\ref{thm:row} already determines the leading corner expectation without the midpoint inequality. Indeed for $h\to\infty$, $h=o(n)$, exchangeability and \eqref{eq:block} give
\[
 h\E X_{11}=R-\E T_1=hx+o(d_n),\qquad
 \frac{d_n}{hx}\le \sqrt{\frac{1+1/x}{h}}\longrightarrow0
\]
by Lemma~\ref{lem:means}. Thus $\E X_{11}\sim x$ throughout the transition.

\begin{corollary}[The Supercritical Drift]\label{cor:drift}
In the rounded model of Corollary~\ref{cor:center}, let $b>a$ and $1/2<\delta<1$. Then
\[
 \begin{aligned}
  \E X_{1,h+1} &= a-\chi n^{\delta-1}+o(n^{\delta-1}),\\
  n^{\delta-1}\E X_{11} &= b-a+\chi n^{\delta-1}+o(n^{\delta-1}).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Here \eqref{eq:rowkl} alone suffices, since $\sqrt{n\log n}=o(h)$. Hence
$\E T_1=ny+o(h)=an-\chi h+o(h)$ by the expansion of $y$ in the proof of Corollary~\ref{cor:center}. Divide by $n$ for the first formula. For the second, use
\[
 n^{\delta-1}\E X_{11}=\frac{n^\delta}{h}
  \left(\frac Rn-\E X_{1,h+1}\right).
\]
Since $\delta>1/2$, the multiplier equals $1+O(n^{-\delta})=1+o(n^{\delta-1})$. Also $R/n=b+O(n^{-1})$. This proves the second assertion.
\end{proof}

\noindent\textit{Comparison with the estimates in the extended version of \cite{DLP}.}
The leading limits agree with Theorem~2.2(ii)--(iii) there. In the last supercritical estimate in each part, the statement on pp.~5--6 of arXiv v5 gives an error $O(n^{1/2-\delta+\epsilon})$ for every $\epsilon>0$. The estimates in the proof on pp.~17--18 retain an additional $n^{\delta-1}$ term. Corollary~\ref{cor:drift} shows that this term is necessary. For $\delta>3/4$ and $0<\epsilon<2\delta-3/2$, the former error is $o(n^{\delta-1})$, while the two coefficients above are nonzero.

The same issue with the truncated subcritical corner estimate in part (iii) can be seen without a limit theorem. Take $B=C=1$, so $x_b=1$, all margins are $n$ and $\E X_{11}=n/(n+h)$ by symmetry. For any $\alpha>0$,
\[
 \left|\E\!\left[X_{11}\wedge n^\alpha\right]-1\right|
 \ge \frac{h}{n+h}\sim n^{\delta-1}.
\]
For $\delta>3/4$, choose $\alpha,\epsilon>0$ with $\alpha+\epsilon<2\delta-3/2$. The bound $O(n^{\alpha+1/2-\delta+\epsilon})$ in the statement is then too small. The proof on p.~18 again includes $n^{\delta-1}$.

\newpage
\section{Counting Across the Singleton Threshold}\label{sec:count}
Return to $h=1$. Write $N_n(R)$ for the number of full tables, and $M_n(D)$ for the number of $n\times n$ tables with every line sum $D$. Let $\Phi,\phi$ denote the standard normal distribution function and density. The question about counts in \cite[\S1.1]{BH} has a particularly simple interpretation in this model.

\begin{corollary}[The Count Profile]\label{cor:count}
Fix $b_+>a$ and $R_+=\lfloor b_+ n\rfloor$. For $m/\sqrt n\to s\in\R$,
\[
 \frac{N_n(R)}{N_n(R_+)}\longrightarrow \Phi(s/\sigma),\qquad
 \sqrt n\left(1-\frac{N_n(R-1)}{N_n(R)}\right)
 \longrightarrow \frac{\phi(s/\sigma)}{\sigma\Phi(s/\sigma)} .
\]
If $b<a$, then $N_n(R-1)/N_n(R)\to q(b)^2/q(C)$. If $m/\sqrt n\to+\infty$, this consecutive ratio tends to one. For $b=a$ and $m/\sqrt n\to-\infty$,
\[
 1-N_n(R-1)/N_n(R)\sim |m|/(n\sigma^2).
\]
\end{corollary}
\begin{proof}
For $0\le R'\le R$, subtracting $R-R'$ from the corner gives the exact identity
\[
 N_n(R')/N_n(R)=\Prob_R(S\le R'),
\]
where the subscript specifies the exceptional total. Apply Theorem~\ref{thm:one}(iii) at $R_+$ for the first limit. For the consecutive ratio the complementary event is $X_{11}=0$. Use the local limit in the proof of Theorem~\ref{thm:one} at $l=R$ in the critical window, and its subcritical and supercritical conclusions when $b<a$ or $m/\sqrt n\to+\infty$. In case (iv) of that theorem the normalizing sum relative to $X_{11}=0$ is asymptotic to $1/\lambda_n$ by the same Riemann sum. Thus the mass at zero is asymptotic to $\lambda_n\sim |m|/(n\sigma^2)$.
\end{proof}

\subsection{An Explicit Bulk Correction}
The count profile involves ratios at a fixed bulk size. To determine the absolute scale we now calculate the completion factor relative to its value at zero. This also gives a second proof of qualitative stability for $h=1$ without the Fourier shift estimate.

\begin{proposition}[Relative Completion Probability]\label{prop:relative}
For $h=1$ and any fixed $K_0$, uniformly over integers $0\le t\le K_0n$,
\begin{equation}\label{eq:correct}
 \frac{A_n(t,t)}{A_n(0,0)}=\Psi_C(t/n)+o(1),\qquad
 \Psi_C(r)=\exp\left(\frac{2Cr-\tfrac32 r^2}{v(C)}\right).
\end{equation}
\end{proposition}
\begin{proof}
Write $z_0=D/n$, $r=t/n$, and let $U,V$ be the two independent compositions of $t$. With probability $1-o(1)$, uniformly in $t$,
\begin{equation}\label{eq:good}
 \max_i(U_i,V_i)\le K\log n,\qquad
 \frac{\|U\|^2+\|V\|^2}{n}=2r+4r^2+o(1).
\end{equation}
For the maximum, the ratio of composition counts at $t-k$ and $t$ gives $\Prob(U_i\ge k)\le (t/(n+t-1))^k$. For concentration, write $(w)_{\underline j}$ and $(w)_{\overline j}$ for falling and rising factorials. Coefficient extraction as in \eqref{eq:composition} gives
\[
 \E (U_1)_{\underline j}(U_2)_{\underline l}
 =j!\,l!\,\frac{(t)_{\underline{j+l}}}{(n)_{\overline{j+l}}}
 = j!\,l!\,r^{j+l}+O_{j,l,K_0}(n^{-1}).
\]
Thus fourth moments are bounded and $\operatorname{Cov}(U_1^2,U_2^2)=O(1/n)$. Chebyshev's inequality with tolerance $n^{-1/4}$ proves \eqref{eq:good} after a constant adjustment. Outside this event the contribution to the ratio is $o(1)$ by \eqref{eq:sup} and \eqref{eq:bh}.

For the residual margins on this event let $Z$ be the typical table. Write $H$ for the lift in \eqref{eq:lift} with deviations $-V,-U$, and put $\delta_n=K'\log n/n$. The ordered-row argument in Lemma~\ref{lem:completion}, with $\epsilon=K\log n/n$, gives $\|Z-z_0\|_\infty=O(\delta_n)$ entrywise. That lemma's proof gives $\sum(Z_{ij}-z_0)^2=O(1)$. The lift $H$ lies in the row space of $A$, so it minimizes the squared norm for the specified deviations. Comparing the optimal entropy with the feasible $z_0+H$ and Taylor expanding both losses with errors bounded by $O(\delta_n)$ times their squared norms gives
\begin{equation}\label{eq:entropyexact}
 \sum f_{z_0}(Z_{ij})=\frac{\|H\|_2^2}{2v(z_0)}+o(1)
 =\frac{2r+3r^2}{2v(C)}+o(1).
\end{equation}

Put $V_0=V_{z_0}$ and $E_0=V_0^{-1/2}(V_Z-V_0)V_0^{-1/2}$. Comparing the two quadratic forms gives $\|E_0\|_{\rm op}=O(\delta_n)$. The diagonal projector calculation in Lemma~\ref{lem:completion} and $\sum (Z_{ij}-z_0)=-t$ give
\begin{align*}
 \log\frac{\Gm(Z)}{\Gm(z_0)}
 &=-\tfrac12\operatorname{tr}E_0+O(n\delta_n^2)\\
 &=-\frac{2n-1}{2n^2v(z_0)}
   \left(-(1+2z_0)t+\sum(Z_{ij}-z_0)^2\right)+o(1)
 =\frac{(1+2C)r}{v(C)}+o(1).
\end{align*}

We verify that the remaining correction cancels. In the pinned coordinates of \eqref{eq:bh}, \cite[Theorems~6.1 and~7.1]{BH} give the central probability divided by $\Gm(Z)$ as $\exp(-\E F_3^2/2+\E F_4)+o(1)$. Here
\[
 F_j=\sum_{i,k} b_j(Z_{ik})(a_{ik}^{\top}\theta)^j,\qquad
 b_3(u)=\frac{v(u)(2u+1)}6,\qquad
 b_4(u)=\frac{v(u)(6u^2+6u+1)}{24},
\]
where $\theta$ is Gaussian with covariance $V_Z^{-1}$. Couple it to the constant-mean Gaussian using a standard Gaussian vector $\xi$ of dimension $d$ and
\[
 \theta=V_0^{-1/2}(I+E_0)^{-1/2}\xi,\qquad
 \theta_0=V_0^{-1/2}\xi .
\]
For fixed $p\ge1$, each cell form at either argument has $L^p$ norm $O(n^{-1/2})$ by the projector identity, and the difference has norm $O(\delta_n n^{-1/2})$, where constants depend on $p$. The $b_j$ are Lipschitz on the compact interval. Expanding the difference of powers and using H\"older's inequality gives
\[
 \|F_j(Z,\theta)-F_j(z_0,\theta_0)\|_{L^2}
 \le K n^2\delta_n n^{-j/2}=o(1)\qquad(j=3,4).
\]
The cubic second moments are bounded by \cite[Theorem~6.1]{BH}, so both correction exponents differ by $o(1)$. All errors are uniform on \eqref{eq:good}. Combining the central probability ratio with the likelihood factor from \eqref{eq:entropyexact} gives exponent
$((1+2C)r-(2r+3r^2)/2)/v(C)$. Averaging proves \eqref{eq:correct}.
\end{proof}

\newpage
\subsection{A Relative-Error Count}
\begin{corollary}[Enumeration with One Exceptional Pair]\label{cor:enumeration}
For $h=1$, let $q_0=q(D/n)$ and set
\[
 H_n(t)=\binom{n+t-1}{n-1}^{\!2}q_0^t,\quad
 l_0=\lfloor an\rfloor,\quad \rho=\frac{q(b)^2}{q(C)},\quad
 \lambda_n=\log\frac{H_n(R)}{H_n(R-1)}.
\]
Then
\begin{equation}\label{eq:universalsum}
 N_n(R)\sim M_n(D)\sum_{t=0}^R H_n(t)\Psi_C(t/n).
\end{equation}
More explicitly, with $\Phi(+\infty)=1$,
\[
 \frac{N_n(R)}{M_n(D)}\sim
 \begin{cases}
 H_n(R)\Psi_C(b)/(1-\rho), & b<a,\\[3pt]
 H_n(R)\Psi_C(a)/\lambda_n, & b=a,\ m/\sqrt n\to-\infty,\\[3pt]
 H_n(l_0)\Psi_C(a)\sqrt{2\pi n}\,\sigma\Phi(s/\sigma),
       & m/\sqrt n\to s\in\R\cup\{+\infty\}.
 \end{cases}
\]
The ordinary count satisfies
\[
 M_n(D)\sim e^{1/2}
 \binom{n+D-1}{D}^{2n}\bigg/\binom{n^2+nD-1}{nD}.
\]
\end{corollary}
\begin{proof}
In \eqref{eq:weight} with $t=u=0$, the prefactor times $A_n(0,0)$ equals $M_n(D)$. Sum \eqref{eq:weight} from $0$ to $R$ and apply Proposition~\ref{prop:relative}. The continuous function $\Psi_C$ stays bounded below by a positive constant on the interval of arguments, so the uniform additive error is a relative $o(1)$ even after summation. This proves \eqref{eq:universalsum}.

Below the threshold the normalized geometric sum in the proof of Theorem~\ref{thm:one}(i) gives $(1-\rho)^{-1}$. In case (iv) of that theorem the mesh is $\lambda_n$ and the limiting integral is one. In both cases $t/n\to b$ in the contributing range. In the last case the mesh is $1/\sqrt n$, the argument of $\Psi_C$ tends to $a$, and the integral is $\int_{-\infty}^s e^{-w^2/v(a)}\,dw=\sqrt{2\pi}\,\sigma\Phi(s/\sigma)$. The bounds in Section~\ref{sec:one} justify discarding the tails in all three cases. Finally apply Canfield and McKay \cite[Theorem~1, (1.2)]{CM}. Their condition (1.1) holds since $D/n\to C>0$ and the dimensions are equal.
\end{proof}

The rounding in $D$ matters in $q_0$. Replacing $q_0$ by its limit before taking a power of order $n$ can change the constant. For instance, if $R=D$ the full count also equals $M_{n+1}(D)$. The first case above reduces to
\[
 \frac{M_{n+1}(D)}{M_n(D)H_n(D)}
 \longrightarrow (1+C)\exp\!\left(\frac{C}{2(1+C)}\right).
\]
Here $1+C=1/(1-q(C))$ and the exponential is $\Psi_C(C)$. One can recover both factors independently by applying \cite{CM} at sizes $n$ and $n+1$ with the same $D$. To see this, put $B_k=\binom{k^2+kD-1}{kD}$. Since $\binom{n+D}{D}/\binom{n+D-1}{D}=1+z_0$, the ratio on the left is asymptotic to $(1+z_0)^{2n+2}q_0^{-D} B_n/B_{n+1}$. For $k=n,n+1$, Stirling's formula gives
\[
 \log B_k=k^2g(D/k)-\tfrac12\log\big(2\pi k^2v(D/k)\big)+o(1).
\]
The first two derivatives of $k^2g(D/k)$ at $n$ are $2n\log(1+z_0)-D\log q_0$ and $2\log(1+z_0)-q_0$, respectively. The third is $O(1/n)$ on $[n,n+1]$. Thus
\[
 \log(B_{n+1}/B_n)=(2n+1)\log(1+z_0)-D\log q_0-q_0/2+o(1),
\]
which gives the stated limit.

\newpage
\subsection{The Covariance Determinant}
In this subsection allow arbitrary positive integers $h$ and $n$. For the full two-block table let $N=h+n$, let $W$ have entries $\alpha=v(x)$, $\beta=v(y)$ and $\gamma=v(z)$ on the corner, sides and bulk, and put $r=h\alpha+n\beta$, $s=h\beta+n\gamma$. The covariance with one redundant sum deleted satisfies
\begin{equation}\label{eq:cofactor}
 \det V_Z=r^{2h-2}s^{2n-2}\beta
       (h^2\alpha\beta+2hn\alpha\gamma+n^2\beta\gamma).
\end{equation}
Indeed the full covariance splits on the symmetric and antisymmetric subspaces as $\Delta\pm W$, with $\Delta=\operatorname{diag}(rI_h,sI_n)$. In each sector the within-block contrasts give eigenvalues $r,s$ with multiplicities $h-1,n-1$. On block constants $\Delta-W$ has eigenvalues $0,N\beta$, while $\Delta+W$ has determinant twice the parenthesis in \eqref{eq:cofactor}. The unit null vector has squared coordinates $1/(2N)$, so each principal cofactor is the product of the nonzero eigenvalues divided by $2N$.

This corrects \cite[(2.20)]{WuNote}. In the expansion following \cite[(2.19)]{WuNote} there are $N(N-1)$ cross pairs contributing second-order minors. For equal cell variances $w$, \eqref{eq:cofactor} gives $(Nw)^{2N-1}/N$, whereas retaining only one pair gives $(Nw)^{2N-1}(1-1/N^2)$. The count above uses only the ordinary square.

\section{The Side-Sum Central Limit Theorem}\label{sec:row}
An approximation for a fixed number of entries does not control their sum over a whole row. Our argument instead compares probabilities of vectors of line sums. We need the leading quadratic cost in each of $h$ coordinates. Errors sublinear in $h$ will suffice, even if $\log n$ is much larger than $h$.

A useful check is the equal-margin case $R=D$, in which $x=y=z=D/(n+h)$. In a row of length $n+h$ the entries are exchangeable and their sum is fixed. Thus any two distinct entries in the row have covariance $-\Var(X_{11})/(n+h-1)$. Consequently
\[
 \Var(T_1)=\frac{nh}{n+h-1}\Var(X_{11}),\qquad
 d_n^2=\frac{nh}{n+h}\,v\!\left(\frac{D}{n+h}\right).
\]
The ratio $\Var(T_1)/d_n^2$ tends to one by the bounded-mean cell limit in Section~\ref{sec:bulk}. The argument below does not require exchangeability across blocks.

\subsection{Squares with an Unbounded Common Mean}
In this subsection and the next, let $N$ denote the order of a single square and let $N$ tend to infinity. We write $p_u$ for the probability of the prescribed margins $(r,c)$ of an $N\times N$ square of independent $\Geom(u)$ entries. Fix $u_*>0$ and allow all $u\ge u_*$. By the pinning convention in Section~\ref{sec:bulk} and the equal-variance case of \eqref{eq:cofactor},
\[
 \Gamma_N(u)=(2\pi v(u))^{-(2N-1)/2}N^{-(N-1)} .
\]
For compatible integer margins define
\[
 \xi_i=\frac{r_i-Nu}{\sqrt{Nv(u)}},\qquad
 \zeta_j=\frac{c_j-Nu}{\sqrt{Nv(u)}},\qquad
 L=\sum_i\xi_i^2+\sum_j\zeta_j^2,\qquad
 \eta=\frac{\max_{i,j}(|r_i-Nu|,|c_j-Nu|)}{Nu}.
\]
The positive constants $c,K$ may change between occurrences and may depend on $u_*$.

\begin{lemma}[Uniform Square Estimates]\label{lem:allscale}
For all sufficiently large $N$,
\begin{equation}\label{eq:universalsup}
 \sup_{r,c}p_u(r,c)\le K\Gamma_N(u).
\end{equation}
For some $\eta_0>0$, if $\eta\le\eta_0$, then
\begin{equation}\label{eq:squarebelow}
 p_u(r,c)\ge \Gamma_N(u)\exp\{-\tfrac12(1+K\eta)L-K(1+\sqrt L)\}.
\end{equation}
\end{lemma}
\begin{proof}
Here we use the full smooth enumeration theorem \cite[Theorem~1.3, \S\S1.4 and 8]{BH}. In the notation of Section~\ref{sec:bulk} it gives $p_Z(r,c)\asymp\Gamma_N(Z)$ at the margins of the typical table $Z$ when all its entries lie between fixed positive multiples of $u$. To check the normalization, their quadratic form on the orthogonal complement of the null vector has determinant $(2N)2^{-(2N-1)}\det V_Z$, by the cofactor argument of Section~\ref{sec:count}. Thus the Gaussian factor is exactly $\Gamma_N(Z)$. The correction factor is bounded above and below as stated after that theorem. The mass of each table in the fiber cancels the entropy factor. The smoothness parameter is fixed since the aspect ratio is one, the ratio of the smallest to largest mean is bounded below and $u\ge u_*$. Section~8 of \cite{BH} removes the polynomial restriction on the upper scale. We use no Fourier tail bound at an unbounded scale.

For small $\eta$ the ordered-row argument of Lemma~\ref{lem:completion} gives $Z_{ij}/u=1+O(\eta)$ uniformly. To see the uniformity, apply it to entries divided by $u$ and to the additive parameters $u\log q(uw)$. Their derivative in $w$ is $1/[w(w+1/u)]$, bounded above and away from zero on $[1/2,2]$. In one column the extreme normalized rows are within $3\eta$ of one. Hence the range of the parameters within every column is $O(\eta)$. Each column average after scaling lies in $[1-\eta,1+\eta]$, giving the assertion.

The feasible lift $H$ of \eqref{eq:lift}, with $n=N$ and $z=u$, satisfies $\max|H_{ij}|\le3u\eta$ and $\sum H_{ij}^2/v(u)\le L$. As $f_u''(w)=1/v(w)$, optimality and Taylor's formula give
\[
 \sum f_u(Z_{ij})\le\sum f_u(u+H_{ij})\le(1+K\eta)L/2,\qquad
 \sum (Z_{ij}-u)^2/v(u)\le K L .
\]
In the trace argument of Lemma~\ref{lem:completion},
$|v(Z_{ij})/v(u)-1|\le K|Z_{ij}-u|/\sqrt{v(u)}$. Cauchy--Schwarz bounds the increase in log determinant by $K\sqrt L$. The likelihood identity there proves \eqref{eq:squarebelow}.

For \eqref{eq:universalsup} fix the total $N^2w$. At a given total the geometric weight is constant. The balancing argument of Lemma~\ref{lem:balanced} maximizes the count at margins with each sum within one of $Nw$. If $w\ge u_*/2$, the argument just given at mean $w$ puts the balanced typical entries within $O(1/N)$ of $w$ in relative terms. Comparing quadratic forms in dimension $2N-1$ therefore costs only a constant in the determinant ratio. Changing from $w$ back to $u$ on this fiber gives
\[
 p_u(r,c)\le K\Gamma_N(w)e^{-N^2 f_u(w)} .
\]
For $w\ge u$ this suffices. For $u_*/2\le w<u$ write $t=\log(u/w)$. Integration of $f_u''(s)\ge c_0/s^2$ between $w$ and $u$ gives
$f_u(w)\ge c_0(t+e^{-t}-1)\ge c_1\min(t^2,t)$. The log ratio of the two Gaussian factors is at most $2Nt$, so the net exponent is bounded above uniformly.

Finally, if $0\le w<u_*/2$, the total probability alone is at most $e^{-N^2 f_u(w)}$, by tilting or directly at $w=0$. Here $f_u(w)\ge c_2\log(1+u)$ by compactness for bounded $u$ and by $f_u(w)=\log(1+u)-w\log q(u)-g(w)$ for large $u$. This dominates the cost $-\log\Gamma_N(u)=O(N(\log N+\log(1+u)))$.
\end{proof}

\subsection{A Quadratic Bound with Uniform Tails}
For a vector use a bar for its arithmetic mean. Compatibility gives $\bar\xi=\bar\zeta$. We charge the common displacement to the rows and center the column deviations. This avoids charging the common total twice.
\begin{lemma}[Tilting the Two Margins]\label{lem:tilt}
There are constants $A,K>0$ such that for all sufficiently large $N$, with
\[
 J_N(t)=\frac{(1-N^{-1/4})t^2}{2(1+A|t|/\sqrt N)},
\]
one has
\begin{equation}\label{eq:globaltilt}
 p_u(r,c)\le\Gamma_N(u)\exp\left\{K N^{2/3}
 -\sum_i J_N(\xi_i)-\sum_j J_N(\zeta_j-\bar\xi)\right\}.
\end{equation}
For scores $a_i,b_j$ bounded in absolute value by $M=o(\sqrt N)$ one also has
\begin{align}
 \log\frac{p_u(r,c)}{\Gamma_N(u)}
 &\le -\sum_i a_i\xi_i-\sum_j b_j(\zeta_j-\bar\xi)
   +\tfrac12\left(\sum_i a_i^2+\sum_j b_j^2\right)\nonumber\\
 &\hspace{12mm}+K\big(1+\sqrt N(M+M^3)\big).
 \label{eq:smalltilt}
\end{align}
A zero probability has logarithm $-\infty$.
\end{lemma}
\begin{proof}
Let $B_j=b_j-\bar b$, $D_p=\sum_i|a_i|^p+\sum_j|b_j|^p$. Exponentially tilt cell $(i,j)$ by
$\lambda_{ij}=(a_i+B_j)/\sqrt{Nv(u)}$, initially with $|a_i|,|b_j|\le c_0\sqrt N$ for a sufficiently small constant $c_0$. The tilted means $w_{ij}$ satisfy $q(w_{ij})=q(u)e^{\lambda_{ij}}$. They are comparable with $u$ and
\[
 |w_{ij}/u-1|\le K(|a_i|+|B_j|)/\sqrt N.
\]
Indeed $w_{ij}/u=e^{\lambda_{ij}}/[1-u(e^{\lambda_{ij}}-1)]$. The centered log moment generating function of one cell at $\lambda$ is
$-u\lambda-\log(1-u(e^\lambda-1))$. Its third derivative along the tilting segment is $v(w)(1+2w)=O(v(u)^{3/2})$ at the intermediate mean $w$. Since $\sum B_j=0$, the sum of the quadratic terms is $(\sum a_i^2+\sum B_j^2)/2\le D_2/2$. The sum of absolute cubic remainders is at most $K D_3/\sqrt N$. Writing $\widetilde p$ for the margin probability in the tilted product, the likelihood identity yields
\begin{equation}\label{eq:tiltidentity}
 \log\frac{p_u}{\widetilde p}
 \le-\sum_i a_i\xi_i-\sum_j b_j(\zeta_j-\bar\xi)+D_2/2+K D_3/\sqrt N
\end{equation}
for feasible margins.

We use a monotonicity of the maximum point mass. If $w\ge u'>0$, then $\Geom(w)$ is the convolution of $\Geom(u')$ with a mixture of zero and $\Geom(w)$, with weight $u'/w$ at the zero component. This follows by dividing the generating functions. Consequently the maximum probability of a vector of sums cannot increase when individual means are increased, by conditioning on the independent added array. For \eqref{eq:smalltilt} take the common lower mean $u(1-KM/\sqrt N)$ and use \eqref{eq:universalsup}. The change of $\log\Gamma_N$ is $O(\sqrt N M)$, giving the claim.

For larger scores we need a sharper estimate of the tilted probability. We claim
\begin{equation}\label{eq:trim}
 \log(\widetilde p/\Gamma_N(u))\le K(N^{2/3}+N^{-1/3}D_2).
\end{equation}
Mark rows with $|a_i|>N^{1/6}$ and columns with $|B_j|>N^{1/6}$. By adding marks on the smaller side, give each side $k$ marks, where $k\le N^{-1/3}D_2$. If $k>N/2$, the minimum mean is at least a fixed multiple of $u$, and monotonicity with \eqref{eq:universalsup} costs $O(N)=O(k)$ in the logarithm.

Otherwise expose the marked intersection first. Each of the $2k$ marked lines must now achieve a prescribed sum in its remaining $N-k$ entries. These strips are independent. Each line costs at most $K/\sqrt{Nv(u)}$ by monotonicity and the negative-binomial maximum at a common mean $c_1u$. In fact, at mean $w\ge c_1u_*$ and length $l$ the mode is within one of $(l-1)w$. At this mode $p$, $p/l\asymp w$ for large $l$, and taking mean $p/l$ only increases the mass. Stirling's bound following \eqref{eq:nbest} gives the asserted estimate uniformly in $w$.

Upon exposure of the strips, the remaining square has means at least $u(1-KN^{-1/3})$. Its margin probability is at most $\Gamma_{N-k}(u)e^{O(N^{2/3})}$ by \eqref{eq:universalsup} and monotonicity. The factor lost in reassembling the square satisfies
\[
 \frac{\Gamma_{N-k}(u)}{\Gamma_N(u)}
 \left(\frac{K}{\sqrt{Nv(u)}}\right)^{2k}
 =(2\pi K^2)^k\left(\frac{N}{N-k}\right)^{N-k-1}\le e^{O(k)}.
\]
This proves \eqref{eq:trim}.

Use the score $l(t)=t/(1+A|t|/\sqrt N)$ on $\xi_i$ and $\zeta_j-\bar\xi$ to define $a_i,b_j$. Choose $A$ large enough for the permitted tilt range. The identity
\[
 t l(t)-l(t)^2=A|t|l(t)^2/\sqrt N
 \ge A|l(t)|^3/\sqrt N
\]
absorbs the cubic error in \eqref{eq:tiltidentity} using half the difference, increasing $A$ if necessary. The term $KN^{-1/3}D_2$ in \eqref{eq:trim} is bounded by $N^{-1/4}\sum t l(t)/2$ for large $N$, summed over the same arguments. This gives \eqref{eq:globaltilt}.
\end{proof}

\subsection{The Bulk Cost Given the Side Sums}
We return to $h\to\infty$, $h=o(n)$ and the notation $\mu,s_x,s_y,d_n$ of Theorem~\ref{thm:row}. Write $t,u\in\{0,\ldots,R\}^h$ for proposed side sums with $\sum t_i=\sum u_j$. Put
\[
 E(t,u)=\frac{\sum_i(t_i-\mu)^2+\sum_j(u_j-\mu)^2}{s_y^2}.
\]
Under $Q$ conditional on these sums, the $2h$ side lines are independent uniform compositions. Let $B_n(t,u)$ be the average over these compositions of the probability, at the constant bulk mean $z$, of the residual ordinary margins. Thus we use $z=(D-hy)/n$ instead of the reference mean $D/n$ in \eqref{eq:average}.

\begin{lemma}[Average Bulk Cost]\label{lem:avgsharp}
For every fixed $K_0$, uniformly over the profiles with $E(t,u)\le K_0 h$,
\begin{equation}\label{eq:bulksharp}
 B_n(t,u)=\Gamma_n(z)\exp\{-h\,v(y)/v(z)+o(h)\}.
\end{equation}
For arbitrary profiles, $B_n(t,u)\le K\Gamma_n(z)$.
\end{lemma}
\begin{proof}
The last assertion follows from Lemma~\ref{lem:completion}. On the stated set, every line mean $t_i/n,u_j/n$ is within $O(\sqrt{h/n})$ of $y$, which stays in a compact subinterval of $(0,\infty)$. Denote the residual ordinary margins by $r,c$ and write
\[
 W_i=(r_i-nz)/\sqrt h,\qquad V_j=(c_j-nz)/\sqrt h,\qquad
 m_0=\bar W=\bar V=\frac{hny-\sum t_i}{n\sqrt h}.
\]
The averages are deterministic and $|m_0|=O(\sqrt{h/n})$ by Cauchy--Schwarz. Both $W_i$ and $V_j$ have mean $m_0$. A coordinate of a uniform composition of $l$ has variance $v(l/n)(n-1)/(n+1)$ by \eqref{eq:composition}. Independence across lines therefore gives
\[
 \E\left[\sum_i W_i^2+\sum_j V_j^2\right]=2n(v(y)+o(1)).
\]
For every fixed $\epsilon>0$, the sum is at most $2n(v(y)+\epsilon)$ with probability bounded below by a positive constant, by Markov's inequality. On this event the largest residual displacement is $O(\sqrt{nh})=o(n)$ and the normalized squared length in Lemma~\ref{lem:allscale} is at most $2h(v(y)+\epsilon)/v(z)$. Applying \eqref{eq:squarebelow} and then letting $\epsilon\downarrow0$ gives the lower bound.

For the reverse inequality let $[w]_L=\max(-L,\min(w,L))$ for $L>0$. We show that for each $\epsilon>0$ one can fix $L$ so that, except with conditional probability at most $e^{-c_\epsilon n}$,
\begin{equation}\label{eq:clip}
 \frac1n\sum_i[W_i]_L^2\ge v(y)-\epsilon,\qquad
 \frac1n\sum_j[V_j-m_0]_L^2\ge v(y)-\epsilon.
\end{equation}
It is important here that the exceptional probability be small compared with $e^{-K h}$.

Take the side giving $W$, with prescribed line sums $u_j$. Before imposing these sums, use independent geometric entries with mean $u_j/n$ along line $j$. Then the $W_i$ are independent across the $n$ ordinary positions, each with mean $m_0$, variance $v(y)+o(1)$ and bounded fourth moment. Indeed the centered fourth moment of a sum of $h$ such independent entries is $O(h^2)$. The other side, with means $t_i/n$, gives the same assertions for $V_j$. Clipping the squares costs at most $O(L^{-2})$ in expectation.

To condition without losing an exponential factor in $n$, retain the first $k=\lfloor(1-\rho)n\rfloor$ positions for a fixed small $\rho>0$. For one line the density of its retained part under conditioning relative to its independent law is at most
\[
 \frac{\sup_l\Prob_{u_j/n}(S_{n-k}=l)}
      {\Prob_{u_j/n}(S_n=u_j)}\le K_\rho
\]
by \eqref{eq:nbest}. Thus conditioning all lines costs at most $K_\rho^h$ for events of these positions. First choose $\rho$ small, then $L$ large, so that the expected sum of the first $k$ clipped squares divided by $n$ exceeds $v(y)-\epsilon/2$ for large $n$. Hoeffding's inequality for the independent positions bounds the lower deviation by $e^{-c n}$. Multiplying by $K_\rho^h=e^{o(n)}$ and using nonnegativity of the omitted squares gives the first bound in \eqref{eq:clip}. The argument with the other collection of line means and the deterministic centering $m_0$ gives the second.

Apply \eqref{eq:smalltilt} with $N=n$, mean $z$ and scores
\[
 a_i=\sqrt{h/(nv(z))}\,[W_i]_L,\qquad
 b_j=\sqrt{h/(nv(z))}\,[V_j-m_0]_L .
\]
The error is $O_L(1+\sqrt h+h^{3/2}/n)=o(h)$. Since $w[w]_L\ge [w]_L^2$, on \eqref{eq:clip} the logarithm of the ratio to $\Gamma_n(z)$ is at most $-h(v(y)-\epsilon)/v(z)+o(h)$. On the exceptional event use \eqref{eq:universalsup}. Averaging and letting $\epsilon\downarrow0$ proves \eqref{eq:bulksharp}.
\end{proof}

\subsection{Weights of the Side-Sum Profiles}
In the rest of the proof abbreviate $d=d_n$ and put
\[
 p_i=\frac{t_i-\mu}{d},\qquad q_j'=\frac{u_j-\mu}{d},\qquad
 \alpha=\frac{d}{s_y},\quad \beta=\frac{d}{s_x},\quad \alpha^2+\beta^2=1.
\]
Write $p=(p_i)$, $q'=(q_j')$ and $E=E(t,u)=\alpha^2(\|p\|^2+\|q'\|^2)$. The bar convention gives $\bar p=\bar q'$. The attainable coordinates lie in the translated lattice $\mathcal L_n=(\mathbb Z-\mu)/d$. We have $c\sqrt h\le d\le K\sqrt n$ by Lemma~\ref{lem:means}.

Let $b_n(l)=\Prob_y(S_n=l)$ in the notation of \eqref{eq:nb}. Under $P$ the probability of $(T,U)=(t,u)$ is proportional to
\begin{equation}\label{eq:profile}
 w(t,u)=\left(\prod_i b_n(t_i)\prod_j b_n(u_j)\right)
 p_x(R\one-t,R\one-u)\, B_n(t,u).
\end{equation}
Here $p_x$ refers to the $h\times h$ corner. The weight is zero outside the allowed range or when the totals disagree. Indeed under $Q$ the side sums have product law. Given these sums the corner margins are fixed and the two squares can be completed independently given the side entries. This proves \eqref{eq:profile} by conditioning on all margins.

Define
\[
 W_*=(2\pi s_y^2)^{-h}\Gamma_h(x)\Gamma_n(z)e^{-h v(y)/v(z)},\qquad
 F(p,q')=\sum_i J_h(p_i)+\sum_j J_h(q'_j-\bar p).
\]
\begin{lemma}[Comparison of Profile Weights]\label{lem:profiles}
Uniformly for compatible profiles the following estimates hold.
\begin{align}
 \frac{w(t,u)}{W_*}&\le e^{Kh-cE-cF(p,q')}, \label{eq:profcoarse}\\
 \frac{w(t,u)}{W_*}&\le e^{o(h)-F(p,q')} &&(E\le K_0h),\label{eq:proffine}\\
 \frac{w(t,u)}{W_*}&\ge e^{-(\|p\|^2+\|q'\|^2)/2-o(h)}
 &&(\|p\|_\infty,\|q'\|_\infty\le M).\label{eq:proflow}
\end{align}
Here $K_0,M$ are arbitrary fixed constants. Profiles in \eqref{eq:proflow} are feasible for large $n$.
\end{lemma}
\begin{proof}
For $0\le l\le R$ the bound
\[
 b_n(l)\le K s_y^{-1}\exp\{-c(l-\mu)^2/s_y^2\}
\]
follows by tilting each entry by a parameter $\lambda=c_0(l-\mu)/n$. For small fixed $c_0>0$ the tilted mean stays in a compact interval, so \eqref{eq:nbest} bounds the tilted mass by $K/s_y$ and the centered log moment generating function costs at most $Kn\lambda^2$. On $E\le K_0 h$ Stirling's formula yields the sharper identity
\begin{equation}\label{eq:sidesharp}
 \log\left(\prod_i b_n(t_i)\prod_j b_n(u_j)\right)
 =-h\log(2\pi s_y^2)-E/2+o(h).
\end{equation}
Indeed $l/n=y+O(\sqrt{h/n})$ throughout. At mean $l/n$ the mass is $(2\pi n v(l/n))^{-1/2}(1+O(1/n))$. The cost $n f_y(l/n)$ of the change of mean is $(l-\mu)^2/(2s_y^2)$ times $1+O(\sqrt{h/n})$. The errors after summation are $o(h)$.

Apply \eqref{eq:globaltilt} to the corner with arguments $-\beta p_i$ and $-\beta q_j'$. The function $J_h$ is even, $J_h(w)\le w^2/2$ and $J_h(\beta w)\ge\beta^2J_h(w)$. By the common-total identity,
\[
 \|q'\|^2=\sum_j(q'_j-\bar p)^2+h\bar p^2,\qquad E/2\ge\alpha^2 F(p,q').
\]
Hence the sum of the side and corner costs is at least $F(p,q')$ up to $o(h)$ on $E\le K_0h$. Lemma~\ref{lem:avgsharp} gives \eqref{eq:proffine}. Keeping half of the coarse side cost $cE$, combining the other half with the corner cost and applying the global bulk bound gives \eqref{eq:profcoarse}, with adjusted constants.

For the lower bound on a bounded box, $t_i,u_j$ are positive and less than $R$ eventually since $\mu/d\to\infty$ and $hx/d\ge hx/s_x\ge c\sqrt h$. In the corner, $\eta=O_M(h^{-1/2})$ and $L=\beta^2(\|p\|^2+\|q'\|^2)=O_M(h)$ in \eqref{eq:squarebelow}. Combine that bound with \eqref{eq:sidesharp} and \eqref{eq:bulksharp} to get \eqref{eq:proflow}.
\end{proof}

For an exact finite example, take $h=2$, $n=3$, $R=4$ and $D=2$. Set $S=T_1+T_2=U_1+U_2$. At $S=4$, specifying $T_1=i$ and $U_1=j$ forces $(T,U)=((i,4-i),(j,4-j))$. Figure~\ref{fig:profiles} shows the resulting counts. They can be reproduced by multiplying the generating functions for the rows. In each row of sum $l$, sum $\prod_j z_j^{a_j}$ over all nonnegative vectors with $\sum_j a_j=l$, marking the side entries by additional variables for their side lines. Extract the coefficient of $z_1^4 z_2^4 z_3^2 z_4^2 z_5^2$ and read the powers of the markers.

\begin{illustration}{fig:profiles}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.87cm,y=1cm]
\node[head] at (3,3.95) {Count by common total $S$};
\foreach \i/\v in \countBars{
 \ifnum\i=4 \def\shadebar{amber}\else\def\shadebar{teal}\fi
 \fill[\shadebar!84] (\i-.32,0) rectangle (\i+.32,{\v/3800});
 \node[font=\footnotesize,above] at (\i,{\v/3800}) {$\v$};
 \node[below] at (\i,0) {$\i$};}
\draw[axis] (-.55,0)--(6.55,0);
\end{scope}
\begin{scope}[shift={(8.48,2.61)},x=.91cm,y=-.58cm]
\node[head] at (1.65,-2.37) {Counts at $S=4$};
\node[ink] at (2,-1.57) {$U_1$};
\node[ink] at (-1.49,2) {$T_1$};
\foreach \i in {0,...,4}{
 \node[ink] at (-.89,\i) {$\i$};
 \node[ink] at (\i,-.87) {$\i$};}
\foreach \i/\j/\v in \sliceCells{
 \pgfmathsetmacro{\tone}{6+\v/36}
 \fill[amber!\tone] (\j-.49,\i-.48) rectangle (\j+.49,\i+.48);
 \node[font=\footnotesize] at (\j,\i) {$\v$};}
\end{scope}
\end{tikzpicture}
\figtext{Exact counts for $33\,062$ labelled tables with both margins $(4,4,2,2,2)$. The highlighted bar contains $9\,351$ tables. The array partitions that bar by the two free coordinates at fixed total. For example, $1\,755$ tables have all four side sums equal to two. The counts illustrate the dimension of the summation in \eqref{eq:profile}.}
\end{illustration}

\subsection{Summation with One Shared Total}
\begin{proof}[Proof of Theorem~\ref{thm:row}]
Put $Z_n=\sum_{t,u}w(t,u)$ and $D_0=\sqrt{2\pi}\,d$. We first show
\begin{equation}\label{eq:masslower}
 Z_n\ge W_* D_0^{\,2h-1}e^{-o(h)}.
\end{equation}
For fixed $M$ set $L_M=\sum_{w\in\mathcal L_n,\,|w|\le M}e^{-w^2/2}$. Group the products of $h$ such weights by the total of the $h$ coordinates. There are at most $2Mhd+1$ possible totals, including the lattice shift. The sum over two vectors with equal totals is the sum of squares of the group weights. By Cauchy--Schwarz and \eqref{eq:proflow},
\[
 Z_n/W_*\ge e^{-o(h)} L_M^{2h}/(2Mhd+1).
\]
Now $L_M/D_0$ tends to the standard normal probability of $[-M,M]$. Divide by $D_0^{2h-1}$, take logarithms divided by $h$, then the lower limit, and finally let $M\to\infty$. This gives \eqref{eq:masslower}. The power $2h-1$ matters even on the logarithmic scale since $\log d$ need not be $o(h)$.

\smallskip\noindent\textit{One side.}
For fixed $\lambda>0$ write $G_\lambda$ for the probability on $\mathcal L_n$ proportional to $e^{-\lambda J_h(w)}$. Uniformly in real shifts $a$,
\begin{equation}\label{eq:grid}
 \sum_{w\in\mathcal L_n} e^{-\lambda J_h(w-a)}
   =D_0(\lambda^{-1/2}+o(1)).
\end{equation}
Indeed $J_h$ is increasing on the positive half-line, tends locally uniformly to $w^2/2$, and satisfies
\begin{equation}\label{eq:envelopeJ}
 J_h(w)\ge c\min(w^2,\sqrt h\,|w|).
\end{equation}
The difference between the sum divided by $d$ and the integral is at most $2/d$ by monotonicity on each half-line. Dominated convergence gives \eqref{eq:grid}. In particular $G_1$ is at total variation distance $o(1)$ from the lattice distribution with weights $e^{-w^2/2}$, by restriction to compact intervals followed by the uniform tail bound.

Let $\mathcal A=\{E\le K_0h\}$. Fix $p$. For each $q'_1,\ldots,q'_{h-1}$ the value of $q'_h$ is forced. Drop its nonnegative cost in $F$ and sum the other $h-1$ costs on the shifted grid using \eqref{eq:grid}. With $\mathbf P$ denoting the law of the scaled profiles under $P$, \eqref{eq:proffine} and \eqref{eq:masslower} give the pointwise bound
\begin{equation}\label{eq:dom1}
 \mathbf P(p,\mathcal A)\le e^{o(h)}G_1^{\otimes h}(p).
\end{equation}
The notation on the left denotes the joint mass of the specified first vector and the event. Off $\mathcal A$, \eqref{eq:profcoarse} gives the same summation with $\lambda=c$ and a prefactor bounded by $\exp((K'-cK_0)h)$, where $K'$ is independent of $K_0$. Fix $K_0$ large enough that
\begin{equation}\label{eq:dom2}
 \mathbf P(p,\mathcal A^c)\le e^{-h}G_c^{\otimes h}(p).
\end{equation}
Both estimates also hold for $q'$ by transposition.

Conditioning on $\mathcal A$ gives a permutation-invariant law on the first vector, of relative entropy $o(h)$ with respect to $G_1^{\otimes h}$ by \eqref{eq:dom1}--\eqref{eq:dom2}. By the chain rule and convexity, relative entropy from a product dominates the sum of the marginal divergences over any disjoint groups of coordinates. Indeed, for disjoint groups the chain rule expresses the divergence of their joint law as the sum of expected conditional divergences. Averaging out the conditioning can only reduce each of these terms. Writing $P_k$ for the conditional law of the first $k$ coordinates, permutation invariance gives
\[
 \lfloor h/k\rfloor\,\KL(P_k\|G_1^{\otimes k})
 \le \KL(P_h\|G_1^{\otimes h})=o(h).
\]
Thus $\KL(P_k\|G_1^{\otimes k})\to0$ for fixed $k$. Pinsker's inequality and \eqref{eq:dom2} now prove the asserted total variation comparison for sums from one side.

\smallskip\noindent\textit{Centering and variance.}
We verify uniform integrability of the square of a scaled coordinate $w$. The part off $\mathcal A$ is negligible by \eqref{eq:dom2} and \eqref{eq:envelopeJ}. For the one-coordinate law $P_1$ conditional on $\mathcal A$, we have $\KL(P_1\|G_1)=o(1)$. On $|w|\le\sqrt h$, \eqref{eq:envelopeJ} gives $J_h(w)\ge c w^2$. For $0<\theta<c/2$, apply the entropy inequality used to prove \eqref{eq:rowkl} to
$H=\theta w^2\one_{\{M<|w|\le\sqrt h\}}$. Then
\[
 \E_{P_1}H\le o(1)+\log\E_{G_1}e^H .
\]
The upper limit of the logarithm tends to zero as $M\to\infty$, by the Gaussian tail bound on this interval. Beyond $\sqrt h$, \eqref{eq:dom1} bounds the second moment contribution by
\[
 e^{o(h)}\,\E_{G_1}\big[w^2\one_{\{|w|>\sqrt h\}}\big]
 \le e^{o(h)-c' h},
\]
using $J_h(w)\ge c\sqrt h\,|w|$ there and summing the exponential tail. This proves convergence of the first two moments, including the error $o(d)$ in replacing $\mu$ by the actual expectation.

\smallskip\noindent\textit{Both sides.}
By the preceding two-coordinate result on one side and uniform integrability of squares, $\E_{\mathbf P}p_1p_2\to0$. Hence
$\E_{\mathbf P}\bar p^2=h^{-1}\E_{\mathbf P}p_1^2+(1-h^{-1})\E_{\mathbf P}p_1p_2\to0$.
Also $h^{-1}\sum_j|q'_j|$ is bounded in probability. For some deterministic $\epsilon_n\downarrow0$ the event
\[
 \mathcal B=\mathcal A\cap
 \left\{|\bar p|\sum_j|q'_j|\le h\epsilon_n\right\}
\]
therefore has probability tending to one. The explicit function $J_h$ is convex with $|J_h'(w)|\le|w|$. On $\mathcal B$,
\[
 \sum_j J_h(q'_j-\bar p)\ge\sum_j J_h(q'_j)-h\epsilon_n .
\]
By \eqref{eq:proffine}, \eqref{eq:masslower} and \eqref{eq:grid}, the law of $(p_1,\ldots,p_h,q'_1,\ldots,q'_{h-1})$ conditional on $\mathcal B$ has density at most $e^{o(h)}$ with respect to $G_1^{\otimes(2h-1)}$. Again the omitted coordinate is forced. The event is invariant under separate row and column permutations. For any fixed mixed selection, permute to avoid the omitted coordinate and pack at least $\lfloor(h-1)/k\rfloor$ disjoint copies among the displayed coordinates. Their marginal laws coincide. The same entropy argument yields convergence in total variation for that selection. Removing the conditioning costs $o(1)$.

Returning to integer sums sends weights $e^{-w^2/2}$ to $\mathcal D_{\mu,d}$. Riemann summation gives the independent normal limits. The second-moment bounds imply uniform integrability of products of two coordinates by $2|uv|\le u^2+v^2$. The mean estimate permits true centering by Slutsky's theorem.
\end{proof}

\subsection{A Local Limit and Higher Moments}
\begin{corollary}[Local Probabilities and Mixed Moments]\label{cor:rowmom}
Under the assumptions of Theorem~\ref{thm:row}, using also the midpoint inequality of \cite[Theorem~1.4]{LY}, each individual side sum satisfies
\[
 \sup_{l\in\mathbb Z}
 \left|d_n P(T_i=l)-\phi\!\left(\frac{l-\mu}{d_n}\right)\right|\longrightarrow0 .
\]
Here $\mu$ may be replaced by $\E T_i$. The joint normal limits in Theorem~\ref{thm:row} hold with convergence of all fixed mixed moments. In the supercritical case of Corollary~\ref{cor:center} with $\delta>1/2$, the divergence to $-\infty$ also holds almost surely for any coupling across sizes.
\end{corollary}
\begin{proof}
To count tables with $T_i=l$, split exceptional row $i$ into two vertices, one incident only to ordinary columns and the other only to exceptional columns. Give them totals $l$ and $R-l$ respectively. Keeping all other sums gives an exact bijection. The split graph stays connected since each other row joins both sets of columns. After negating the column equations and removing a redundant equation the coefficient matrix is a reduced incidence matrix, as in Corollary~\ref{cor:mom}. The right-hand sides at $l-1,l,l+1$ are in arithmetic progression, the fibers are finite, and the integer support is an interval by unimodularity. Thus the masses of $T_i$ are log-concave. Transposition handles $U_j$.

Write $w_l=(l-\mu)/d_n$, $f_n(w_l)=d_n P(T_i=l)$ and $g=\log\phi$. By Theorem~\ref{thm:row} and Gaussian Riemann summation,
\[
 \frac{1}{d_n}\sum_l|f_n(w_l)-\phi(w_l)|\longrightarrow0 .
\]
For each real $t$ we can therefore choose lattice points tending to $t$ where $f_n$ tends to $\phi(t)$. Indeed on each fixed neighborhood the minimum absolute error tends to zero, and we may shrink the neighborhoods by a diagonal choice.

Consider any sequence of lattice points $\omega_n\to t$. Fix $r>0$ and choose such approximating points for $t-2r,t-r,t+r$. Eventually $\omega_n$ lies between the latter two points, hence in the support. By concavity of the linear interpolation of $\log f_n$, the chord through the latter two points gives a lower bound and the extension of the first chord gives an upper bound. Taking limits,
\[
 \frac{g(t-r)+g(t+r)}2
 \le\liminf_n\log f_n(\omega_n)
 \le\limsup_n\log f_n(\omega_n)
 \le 2g(t-r)-g(t-2r).
\]
Letting $r\downarrow0$ proves convergence along every such sequence, hence uniform convergence on compact sets by subsequence extraction.

The slopes of the chords of $\log f_n$ between grid points nearest $1,2$ and nearest $-2,-1$ tend to $-3/2$ and $3/2$ respectively. Extending them outwards bounds $f_n(w)$ by $K e^{-c|w|}$ on the tails. This proves the uniform local limit. The mean estimate in Theorem~\ref{thm:row} and uniform continuity of $\phi$ allow the stated recentering. Summing the exponential bound gives uniform integrability of each fixed power, and H\"older's inequality gives the result for mixed moments.

Finally, for $b>a$,
$P(|T_i-\mu|>\epsilon h)\le K'e^{-c_\epsilon h/\sqrt n}$, summable when $\delta>1/2$. Apply Borel--Cantelli and use $\mu-an\sim-\chi h$ from Corollary~\ref{cor:center}.
\end{proof}

\medskip
\subsection*{Scope and Further Questions}
Theorem~\ref{thm:row} gives independent normal limits for any fixed number of distinct side sums. In the full vectors the row and column totals agree exactly. A natural next statistic is their common total $\sum_i T_i$. Its variance involves all the covariances between distinct sums. Fixed-dimensional convergence alone does not determine their accumulated contribution.

A second question concerns the size of the sample in Theorem~\ref{thm:many}. For corner entries, \eqref{eq:TV} allows $o(h/\log(h+1))$ observations in any pattern. How far can this be extended for a single row, or for a sample meeting each row and column at most once? These patterns have different constraints. In the first case, observing all $h$ entries already determines a side sum.

\medskip
\noindent\textbf{Use of AI tools.}
OpenAI's Codex was used to develop and check proof arguments, search the literature, draft and revise the manuscript, and generate the figures and verification code.

\end{document}